\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor={blue!45!black},citecolor={blue!45!black},urlcolor={blue!45!black}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\Ostar}{O^{*}}
\newcommand{\F}{\mathcal{F}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Pp}{P^{\prime\prime}}
\DeclareMathOperator{\cl}{cl}

\title{Flip distance:\\[2pt] $1.999$-approximation and $O(3.99^n)$-time exact algorithm}
\author{L\'{a}szl\'{o} Kozma\\Dresden University of Technology}
\date{December 2026}

\begin{document}

\maketitle

\begin{abstract}
The flip distance between two triangulations of a convex polygon is the minimum number of diagonal flips that transform one into the other; equivalently, it is the rotation distance between two binary trees, or the graph distance between two vertices of the skeleton of the associahedron.  The problem of computing this distance  was recently shown to be NP-hard. 

Two natural bounds have resisted improvement for decades. First, a $2$-approximation of the distance results from a simple observation of Sleator, Tarjan, and Thurston from the 1980s: diagonals common between the source and target triangulation are never flipped. Second, breadth-first search over all triangulations of a convex $n$-gon (counted by the Catalan numbers) computes the distance in time and space $\Ostar(4^n)$. We improve both bounds, giving a deterministic polynomial-time algorithm with approximation ratio $2048/1025=2-2/1025<1.9981$, and an exact algorithm that computes the distance together with a shortest flip sequence in time and space $O(3.989^n)$.

The approximation algorithm rests on a theorem of Pournin and Wang: if the three sides of a triangle appear along a geodesic of the flip graph, then the triangle itself must appear.  The exact algorithm restricts breadth-first search to triangulations that pass certain local tests, where every geodesic must pass these.
\end{abstract}

\textbf{AI note:} The paper was produced through the interaction with generative AI tools (GPT Astra 6.3, and Claude Opus 5.5).  
The author formulated the research questions and gave the initial suggestion to use the Pournin-Wang triangle result towards a decomposition and win-win strategy for approximation. The author has tried (unsuccessfully) to implement such an approach several times during the past (pre-AI) years. All other ideas and technical work, as well as the generation of the article text were done by the AI tools, with only light editing by the author. The document is a draft technical note, not intended for journal or conference publication.

\section{Introduction}\label{sec:intro}

\subsection{Flips and rotations}

Let $P$ be a convex polygon whose $n\ge3$ vertices are labelled $0,1,\dots,n-1$ in counterclockwise order. A \emph{diagonal} is a segment joining two nonconsecutive vertices, and the $n$ segments joining consecutive vertices form the boundary $\partial P$. A \emph{triangulation} of $P$ is a maximal set of pairwise noncrossing diagonals; it has $n-3$ diagonals and divides $P$ into $n-2$ triangles. Given a triangulation $X$ and a diagonal $e\in X$, the two triangles of $X$ on either side of $e$ form a convex quadrilateral, and replacing $e$ by the other diagonal of this quadrilateral is a \emph{flip}. The \emph{flip graph} $\F(P)$ has the triangulations of $P$ as vertices and the flips as edges. It is connected, and the \emph{flip distance} $d(S,T)$ of two triangulations is the length of a shortest path between them; such a path is a \emph{geodesic}. The number of triangulations is the Catalan number $C_{n-2}$, where $C_m=\binom{2m}{m}/(m+1)=\Theta(4^m m^{-3/2})$.

Triangulations of an $n$-gon are in bijection with binary trees with $n-2$ internal nodes, or equivalently with binary search trees on the keys $1,\dots,n-2$; see Figure~\ref{fig:rotation}. Regard the boundary edge $\{0,n-1\}$ as the root edge. In a triangulation $X$, the triangle on the root edge has a third vertex $i\in\{1,\dots,n-2\}$, which becomes the root of the tree, with key $i$. The subpolygons on the vertices $0,\dots,i$ and $i,\dots,n-1$ recursively yield the left and the right subtree. Diagonals of $X$ correspond to edges of the tree, and flipping the diagonal shared by the triangles of two adjacent nodes is exactly a rotation at the tree edge joining them. Hence the flip distance between triangulations of an $n$-gon equals the rotation distance between the corresponding binary trees with $n-2$ nodes~\cite{CW82,STT88}. We use the language of triangulations throughout.

\begin{figure}[t]
\centering
\includegraphics{fig-rotation.pdf}
\caption{A triangulation of a hexagon and its binary search tree on the keys $1,\dots,4$; the root edge is $\{0,5\}$, and each triangle is labelled by its middle vertex. Flipping the diagonal $\{0,3\}$ to $\{2,5\}$ (highlighted) is a rotation at the tree edge joining the keys $3$ and $2$.}
\label{fig:rotation}
\end{figure}

\subsection{Flip and rotation distance}

Rotations are the elementary restructuring operation of binary search trees: they change the shape of a tree while preserving the in-order of its keys, and balanced and self-adjusting trees, from AVL trees to splay trees~\cite{ST85}, are maintained by sequences of rotations. The rotation distance between two trees is the minimum number of rotations needed to reshape one into the other. Questions of this kind are at the heart of the binary search tree model in which Sleator and Tarjan formulated the dynamic optimality conjecture~\cite{ST85}, and in which lower bounds such as Wilber's~\cite{Wil89} and the geometric view of Demaine et al.~\cite{DHIKP09} are stated.

From a geometric point of view, the flip graph of a convex $n$-gon is the $1$-skeleton of the $(n-3)$-dimensional associahedron~\cite{Sta63,Lod04}, a polytope that appears in homotopy theory, in the theory of cluster algebras, where the flip graph is the exchange graph of the cluster algebra of type $A_{n-3}$~\cite{FZ03}, and in many other contexts. The flip distance is the graph distance on this $1$-skeleton. Sleator, Tarjan and Thurston~\cite{STT88} showed that the diameter of the flip graph is $2n-10$ for all large $n$, using volume estimates for polyhedra in hyperbolic space. Pournin~\cite{Pou14} later gave a combinatorial proof that the diameter is $2n-10$ for all $n\ge13$, and Dehornoy~\cite{Deh10} developed further combinatorial methods for lower bounds on rotation distance. More generally, flip graphs of triangulated surfaces serve as combinatorial models of mapping class groups~\cite{DP19}, and the convex polygon is the most basic case. Finally, flips are the prototypical local move in reconfiguration problems~\cite{Nis18}; flip graphs of triangulations of planar point sets have been studied since Lawson's connectivity theorem~\cite{Law72}, see~\cite{HOS96,HNU99} and the survey~\cite{BH09}.

\subsection{Known results}

Computing the flip distance is NP-complete for triangulations of planar point sets~\cite{LP15} and even APX-hard~\cite{Pil14}, and it is NP-complete for triangulations of simple polygons~\cite{AMP15}. Whether the convex case, that is, rotation distance, is NP-hard was a well-known open problem for a long time; it was recently answered affirmatively by Dorfer~\cite{Dor26}. Hardness of approximation in the convex case remains open.

On the algorithmic side, the convex problem is fixed-parameter tractable in the distance $d$: Cleary and St.~John~\cite{CSJ09} gave a kernel of linear size, which was improved to $2d$ by Lucas~\cite{Luc10} and to $(1+\eps)d$ for every $\eps>0$ by Bosch-Calvo and Kelk~\cite{BCK23}, and Li and Xia~\cite{LX23} gave an $O(3.82^d)$-time algorithm that uses polynomial space. For point sets, see~\cite{KSX17,FLMW21}. As for approximation, Cleary and St.~John~\cite{CSJ10} gave a linear-time $2$-approximation. Li and Zhang~\cite{LZ98} obtained ratios below $2$ for restricted classes of inputs, e.g., $2-2/(4(\Delta-1)(\Delta+6)+1)$ when every vertex is incident to at most $\Delta$ diagonals of each triangulation, note that these ratios are in general, not bounded away from $2$.

\subsection{Two easy barriers}\label{sec:barriers}

For triangulations $S$ and $T$ we write $k(S,T)=|S\setminus T|=|T\setminus S|$ for the number of diagonals of $S$ that do not belong to $T$.

\paragraph{Factor two.} Three classical facts (proved in Section~\ref{sec:prelim}) give a $2$-approximation.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item $d(S,T)\ge k(S,T)$, because every diagonal of $T\setminus S$ has to be inserted by some flip.
\item A diagonal common to $S$ and $T$ is never flipped on a geodesic from $S$ to $T$~\cite{STT88}. Hence the problem splits along common diagonals into independent pieces, and the distances of the pieces add up.
\item For every vertex $v$, routing through the fan at $v$ gives $d(S,T)\le 2(n-3)-\deg_S(v)-\deg_T(v)$, where $\deg_X(v)$ is the number of diagonals of $X$ incident to $v$.
\end{enumerate}
On a piece without common diagonals we have $k=n-3$, so $k\le d\le 2k$ on every piece, and hence also for the whole instance. Both inequalities can be nearly tight. The fans at two adjacent vertices share no diagonal and are at distance exactly $k$, whereas there are pairs without common diagonals at distance $2n-10=2k-4$~\cite{STT88,Pou14}. An algorithm with ratio below $2$ must therefore shorten the fan route considerably whenever $d$ is considerably smaller than $2k$, without knowing $d$.

\paragraph{Base four.} The flip graph has $C_{n-2}=\Theta(4^n n^{-3/2})$ vertices, each of degree $n-3$. Breadth-first search therefore computes $d(S,T)$ and a geodesic in time and space $\Ostar(4^n)$, where $\Ostar$ hides polynomial factors in $n$. Parameterized algorithms do not improve on this in the worst case, since $d$ can be as large as $2n-10$: the bound $O(3.82^d)$ of~\cite{LX23} only gives $O(14.6^n)$, and kernels of size $(1+\eps)d$ may still have almost $2n$ vertices.

\medskip
To the best of our knowledge, neither of these two simple bounds had been improved for general instances.

\subsection{Our results}

\begin{mainthm}\label{thm:approx}
There is a deterministic polynomial-time algorithm that, given two triangulations $S$ and $T$ of a convex polygon, outputs a flip sequence from $S$ to $T$ of length at most
\[ \frac{2048}{1025}\,d(S,T)\;=\;\Bigl(2-\frac{2}{1025}\Bigr)\,d(S,T)\;<\;1.9981\,d(S,T). \]
\end{mainthm}

\begin{mainthm}\label{thm:exact}
There is a deterministic algorithm that, given two triangulations $S$ and $T$ of a convex $n$-gon, computes $d(S,T)$ and a shortest flip sequence from $S$ to $T$ in time and space $O(3.989^n)$.
\end{mainthm}

The approximation algorithm never computes a geodesic: it builds two flip sequences directly from the inputs and returns the shorter one; geodesics appear only in the analysis. We have not tried to optimize the constants; Remark~\ref{rem:constants} explains how they arise. The exact algorithm, like breadth-first search, uses exponential space.

\subsection{Overview of the techniques}\label{sec:overview}

\paragraph{The approximation algorithm.}
Consider an instance without common diagonals, so that $k=n-3$, and write $d(S,T)=k+r$; we call $r$ the \emph{excess}. A geodesic inserts every diagonal of $T$ exactly once, and in addition it inserts and later removes exactly $r$ \emph{temporary} diagonals, which belong to neither $S$ nor $T$ (Corollary~\ref{cor:convex}). If $r\ge\eps k$, the fan route is already within a factor $2/(1+\eps)$ of optimal. The task is therefore to beat $2k$ by a constant factor on instances with $r\le\eps k$, without knowing $r$.

The model situation is a \emph{run}: consecutive boundary vertices $v_1,\dots,v_L$, each incident to exactly one diagonal of $S$, all going to a common apex $p$, and to exactly one diagonal of $T$, all going to a common apex $q\neq p$. A fan route spends about two flips per run vertex. However, as soon as the triangle formed by $p$, $q$ and an end of the run is present, $L-1$ flips replace the fan of $p$ by the fan of $q$, and each of these flips removes one diagonal of $S$ and inserts one diagonal of $T$ (Figure~\ref{fig:sweep}). Our structure lemma (Lemma~\ref{lem:structure}) shows that in a suitably reduced instance, small excess forces exactly this situation: all but at most $8r-2$ vertices are \emph{simple}, that is, incident to exactly one diagonal of each triangulation; consecutive simple vertices form runs; and the runs are long in aggregate.

The structure lemma is proved by double counting along a geodesic. Every triangle of $S$ must be destroyed and every triangle of $T$ created. We mark the triangles of $S$ at their first destruction and those of $T$ at their last creation, which places $2k+2$ marks on $k+r$ flips. If every flip carries at most two marks, then all but $O(r)$ flips carry exactly two, and most of these are \emph{mixed}: they switch the triangle on a boundary edge directly from its apex in $S$ to its apex in $T$. Chains of mixed flips sweep along runs.

\paragraph{The role of the Pournin--Wang theorem.}
The proviso that every flip carries at most two marks is where the theorem of Pournin and Wang can be used. A flip involves four vertices, hence six vertex pairs, each of which is an edge just before or just after the flip. If one of these pairs is a temporary diagonal, the two faces of the flip that contain it are triangles of neither $S$ nor $T$, and the flip carries at most two marks. Otherwise all six pairs are edges of the \emph{overlay} $G=S\cup T\cup\partial P$, and the four vertices span a complete graph $K_4$ in $G$. If we draw $S$ inside the polygon and $T$ outside, $G$ becomes a triangulation of the sphere, and for $n\ge5$ a $K_4$ in such a triangulation forces a \emph{separating triangle}: a $3$-cycle $abc$ of $G$ that is not a face. Its sides belong to $S\cup T\cup\partial P$, say $ab,bc\in S\cup\partial P$ and $ac\in T$. Along any geodesic, all three sides appear: the first two at the start, the third at the end. The theorem of Pournin and Wang~\cite{PW21} (Theorem~\ref{thm:PW}) guarantees that the triangle $abc$ itself is present at some moment~$t$. Before $t$, the sides $ab$ and $bc$ are never removed, and after $t$ the side $ac$ is never removed. Hence the flips before $t$ act separately on the three regions cut off by $ab$ and $bc$, the flips after $t$ act separately on the two regions cut off by $ac$, and regrouping them shows that $d(S,T)$ is exactly the sum of the distances of two smaller instances (Lemma~\ref{lem:split}). These instances are defined without reference to the geodesic or to $t$, so they can be computed. In other words, the Pournin--Wang theorem provides an exact checkpoint: a configuration that every geodesic must pass through, at which the problem decomposes without loss, just as it decomposes along common diagonals by the classical observation of Sleator, Tarjan and Thurston~\cite{STT88}. Once both kinds of splitting are exhausted, the overlay of every piece is a $4$-connected triangulation of the sphere, hence contains no $K_4$, and every flip of every geodesic involves a temporary diagonal. This property allows to convert small excess into useful structure. Without the splitting, the excess can vanish in instances without any useful structure: the fans at two adjacent vertices are at distance exactly $k$, and their overlay has many separating triangles.

\paragraph{Coordinating the runs.}
To benefit from a run $R$, we must at some moment create its \emph{switch triangle}, spanned by its two apices and an end of the run. The switch triangles of different runs may cross, and a switch may destroy diagonals that another run still needs. We cut the boundary at a non-simple vertex and classify the runs into six types according to the relative order of $p$, $q$ and $R$. Within one type there is an order in which the switches never conflict (Lemma~\ref{lem:order}); a similar observation is used by Dorfer~\cite{Dor26}. We keep the type of largest total weight, turn all other simple vertices into ears at a cost of two flips each, and contract every selected run to a single vertex $w$. In the contracted polygon a switch costs nothing: it is a moment at which the triangle $wpq$ is present, and at which the edge at $w$ that must be kept changes from $wp$ to $wq$. A recursive bisection tour visits all switch triangles in the required order using $O(1)$ flips per switch (Lemma~\ref{lem:tour}). Normalization maps the tour to a walk that keeps all required edges, without making it longer (Lemma~\ref{lem:normwalk}), and undoing the contractions turns each switch into a sweep of $|R|-1$ flips (Lemma~\ref{lem:lift}). Runs with more than $184$ vertices adequately pay for their share of the tour, and the resulting flip sequence has length at most $\frac{11}{6}k+\frac{512}{3}r$. Returning the shorter of this sequence and the fan route gives the ratio $2048/1025$.

\paragraph{The exact algorithm.}
Breadth-first search explores all $C_{n-2}\approx 4^n$ triangulations. We show that geodesics avoid most of them. Let $U$ lie on a geodesic from $S$ to $T$, and let $R\in\{S,T\}$. A geodesic from $R$ to $U$ consists of $n-3-c_R(U)$ insertions of diagonals of $U$ and $x_R(U)$ further flips, where $c_R(U)$ is the number of diagonals that $R$ and $U$ share and $x_R(U)$ is the number of temporary diagonals. Since $d(S,T)\le 2(n-3)$ by the fan route, we obtain $x_S(U)+x_T(U)\le c_S(U)+c_T(U)$: a triangulation on a geodesic wastes few flips relative to both endpoints, unless it shares many diagonals with them. Such waste is visible in the ears of $U$. A typical triangulation has about $n/4$ ears, but an ear of $U$ at a vertex that is not an ear in $S$ or $T$ must have been created along the way, which requires removing a diagonal at that vertex. We show that each such ear, at a vertex of a large set $H$ of good vertices, can be charged either to a temporary diagonal, with at most two ears per temporary diagonal, or to one of a few auxiliary tagged chords (Lemma~\ref{lem:charging}). Consequently, every triangulation on a geodesic has few ears in $H$, or shares many diagonals with $S$ or $T$, or has many tagged ears. Each of these three properties holds only for an exponentially small fraction of all triangulations, which we prove by generating function estimates based on the representation $C_j=\int x^j\,d\mu(x)$ of the Catalan numbers as the moments of a probability measure. Breadth-first search restricted to the union of the three families finds a geodesic. The set $H$ is large unless one of the inputs has many ears or there are many simple vertices. In the first case, flips that create ears of the target are safe and can be forced, which shrinks the search space; in the second case, a deletion recurrence based on Pournin's contraction argument~\cite{Pou14} applies. The Pournin--Wang theorem is not needed for the exact algorithm.

\paragraph{Organization.} Section~\ref{sec:prelim} collects the basic tools: contractions, normalization, and their classical consequences. Section~\ref{sec:approx} proves Theorem~\ref{thm:approx} and Section~\ref{sec:exact} proves Theorem~\ref{thm:exact}. Section~\ref{sec:concl} contains concluding remarks.

\subsection{Preliminaries}\label{sec:prelim}

\paragraph{Notation.}
Vertices of $P$ are identified with the elements of $\mathbb{Z}_n$. The \emph{cyclic length} of a diagonal $\{a,b\}$ is the number of boundary edges on the shorter of the two boundary arcs between $a$ and $b$; it is at least $2$. For a triangulation $X$ and a vertex $v$, $\deg_X(v)$ is the number of diagonals of $X$ incident to $v$. If $\deg_X(v)=0$, then $X$ contains the \emph{ear diagonal} $\{v-1,v+1\}$, and $v$ is an \emph{ear} of $X$; we write $e(X)$ for the number of ears. For $n\ge4$ ears are pairwise nonadjacent, and they correspond to the leaves of the \emph{dual tree} of $X$, whose nodes are the triangles of $X$ and whose edges join triangles that share a diagonal. Two diagonals are \emph{compatible} if they do not cross; diagonals that share an endpoint are compatible. Every set of pairwise compatible diagonals extends to a triangulation. If a subpolygon $Y$ is bounded by edges of $X\cup\partial P$, then $X|_Y$ denotes the triangulation of $Y$ induced by $X$. We regard a triangulation both as a set of diagonals and as a set of triangles. A triangle is a \emph{face} of $X$ if it is one of its triangles; since the vertices are in convex position, a triangle is a face of $X$ as soon as its three sides belong to $X\cup\partial P$. A \emph{walk} in $\F(P)$ is a sequence of triangulations in which consecutive members are equal or adjacent; its length is the number of consecutive pairs that are adjacent.

\paragraph{The fan route.}
The \emph{fan} $F_v$ at a vertex $v$ is the triangulation all of whose diagonals are incident to $v$. Then $d(X,F_v)=n-3-\deg_X(v)$ for every triangulation $X$. Indeed, a flip changes $\deg(v)$ by at most one; and if $X\neq F_v$, then some triangle $vab$ of $X$ has a diagonal $ab$ as its side opposite to $v$, and flipping $ab$ creates a diagonal at $v$. Consequently,
\begin{equation}\label{eq:fan}
d(S,T)\;\le\;2(n-3)-\deg_S(v)-\deg_T(v)\qquad\text{for every vertex } v.
\end{equation}

\paragraph{Contractions.}
Let $u$ and $u'=u+1$ be adjacent vertices of $P$. The \emph{elementary contraction} of $uu'$ identifies $u'$ with $u$; it maps $P$ to a convex polygon with $n-1$ vertices. A \emph{contraction} is a composition of elementary contractions. It is given by a surjection $\varphi$ from the vertices of $P$ onto the vertices of a convex polygon $P'$ that weakly preserves the cyclic order and whose fibres are boundary arcs. For a triangulation $X$ of $P$, we let $\varphi(X)$ be the set of triangles $\varphi(\tau)$, where $\tau$ ranges over the triangles of $X$ whose three vertices have distinct images.

\begin{lemma}[Contraction]\label{lem:contraction}
Let $\varphi\colon P\to P'$ be a contraction with $|P'|\ge3$, and let $X$ be a triangulation of $P$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item $\varphi(X)$ is a triangulation of $P'$. If $ab\in X\cup\partial P$ and $\varphi(a)\neq\varphi(b)$, then $\varphi(a)\varphi(b)\in\varphi(X)\cup\partial P'$.
\item Let $X$ and $Y$ differ by a flip whose quadrilateral has vertex set $Q$. If $\varphi$ is injective on $Q$, then $\varphi(X)$ and $\varphi(Y)$ differ by the flip in the quadrilateral $\varphi(Q)$. Otherwise $\varphi(X)=\varphi(Y)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Both statements are preserved under composition: in (b), once two vertices of $Q$ have the same image, they keep having the same image. It therefore suffices to consider an elementary contraction of $uu'$.

(a) The only triangle of $X$ that contains both $u$ and $u'$ is the triangle on the boundary edge $uu'$; it degenerates, and the other $n-3$ triangles map to triangles of $P'$. Since the map weakly preserves the cyclic order, it maps compatible diagonals to compatible diagonals, so the image triangles have pairwise compatible sides. They are pairwise distinct, because two triangles of $X$ with the same image would have the form $uxy$ and $u'xy$, and these overlap. Hence the image triangles have pairwise disjoint interiors. Their sides extend to a triangulation of $P'$, of which each image triangle is a face; as a triangulation of $P'$ has exactly $(n-1)-2$ faces, the images form a triangulation. A diagonal $ab$ of $X$ with $\varphi(a)\ne\varphi(b)$ is a side of two triangles of $X$, at most one of which degenerates, so its image is an edge of $\varphi(X)$; boundary edges map to boundary edges or degenerate.

(b) If $Q$ contains both $u$ and $u'$, then $uu'$ is a side of the quadrilateral, so before and after the flip the triangle on $uu'$ is one of the two triangles inside $Q$, and it degenerates. The images of the other $n-4$ triangles, which $X$ and $Y$ share, are $(n-1)-3$ of the $(n-1)-2$ faces of $\varphi(X)$ and of $\varphi(Y)$, and the remaining face is determined by them; hence $\varphi(X)=\varphi(Y)$. Otherwise the triangle on $uu'$ lies outside $Q$ and is shared by $X$ and $Y$, the four triangles involved in the flip map to triangles, and $\varphi(X)$ and $\varphi(Y)$ differ exactly by the flip in $\varphi(Q)$.
\end{proof}

\paragraph{Normalization.}
Let $e=ab$ be a diagonal of $P$, and let $L$ and $R$ be the sets of vertices strictly on the two sides of $e$. Let $P_L$ and $P_R$ be the subpolygons with vertex sets $L\cup\{a,b\}$ and $R\cup\{a,b\}$. Let $\varphi_R$ be the contraction of $P$ onto $P_L$ that maps $R\cup\{b\}$ to $b$, and let $\varphi_L$ be the contraction onto $P_R$ that maps $L\cup\{a\}$ to $a$. For a triangulation $X$ define
\[ N_e(X)\;=\;\varphi_R(X)\cup\varphi_L(X)\cup\{e\}. \]
Note that the two nontrivial fibres $R\cup\{b\}$ and $L\cup\{a\}$ partition the vertex set of $P$. This normalization is a variant of the one used by Sleator, Tarjan and Thurston~\cite{STT88}.

\begin{lemma}[Normalization]\label{lem:norm}
Let $e$ be a diagonal of $P$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item $N_e(X)$ is a triangulation of $P$ that contains $e$, and $N_e(X)=X$ if $e\in X$.
\item Every diagonal of $X$ that is compatible with $e$ belongs to $N_e(X)$.
\item If $X$ and $Y$ are adjacent, then $N_e(X)$ and $N_e(Y)$ are equal or adjacent; they are equal if the flip between $X$ and $Y$ inserts or removes $e$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Lemma~\ref{lem:contraction}, $\varphi_R(X)$ and $\varphi_L(X)$ triangulate $P_L$ and $P_R$, so together with $e$ they triangulate $P$. If $e\in X$, the triangles of $X$ in $P_R$ have all their vertices in $R\cup\{a,b\}$ and degenerate under $\varphi_R$, while $\varphi_R$ fixes the triangles in $P_L$; hence $\varphi_R(X)=X|_{P_L}$, and similarly $\varphi_L(X)=X|_{P_R}$.

(b) A diagonal $f\in X$ compatible with $e$ lies in $P_L$ or in $P_R$, say in $P_L$. Then $\varphi_R$ fixes both endpoints of $f$, and by Lemma~\ref{lem:contraction}(a), $f$ is an edge of $\varphi_R(X)\cup\partial P_L$; it is a diagonal of $P_L$ unless $f=e$.

(c) Let $Q$ be the vertex set of the quadrilateral of the flip. If $\varphi_R$ is injective on $Q$, then $Q$ contains at most one vertex of $R\cup\{b\}$, hence at least three vertices of $L\cup\{a\}$, and $\varphi_L$ is not injective on $Q$. By Lemma~\ref{lem:contraction}(b), at most one of the two parts changes, and it changes by a flip. If the flip inserts or removes $e$, then $Q$ consists of $a$, $b$, one vertex of $L$ and one vertex of $R$; it meets both $R\cup\{b\}$ and $L\cup\{a\}$ in two vertices, and neither part changes.
\end{proof}

\begin{corollary}[\cite{STT88}]\label{cor:convex}
Let $\gamma$ be a geodesic from $S$ to $T$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item No flip of $\gamma$ inserts or removes a diagonal of $S\cap T$.
\item For every diagonal $f$, the set of times at which $f$ is present on $\gamma$ is an interval. In particular, every diagonal of $T\setminus S$ is inserted exactly once and never removed, every diagonal of $S\setminus T$ is removed exactly once and never inserted, and every other diagonal that occurs on $\gamma$ is inserted once and removed once.
\item $d(S,T)=k(S,T)+t$, where $t$ is the number of diagonals in neither $S$ nor $T$ that occur on $\gamma$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) For $e\in S\cap T$, applying $N_e$ to $\gamma$ gives a walk from $N_e(S)=S$ to $N_e(T)=T$ that is shorter than $\gamma$ if some flip of $\gamma$ inserts or removes $e$. (b) If $f$ is present at times $i<j$, then (a) applied to the subpath of $\gamma$ between these times, which is a geodesic, shows that $f$ is present throughout. (c) Every flip inserts exactly one diagonal; count the insertions using (b).
\end{proof}

\begin{lemma}[Safe flips~\cite{STT88}]\label{lem:safe}
Let $X$ and $T$ be triangulations, and let $e\in T\setminus X$ be a diagonal that crosses exactly one diagonal $f$ of $X$. Then flipping $f$ in $X$ inserts $e$, and $d(X-f+e,\,T)=d(X,T)-1$.
\end{lemma}

\begin{proof}
Since $e$ crosses only $f$, the quadrilateral of $f$ has $e$ as its other diagonal. By parts (a) and (b) of Lemma~\ref{lem:norm}, the triangulation $N_e(X)$ contains $e$ and all diagonals of $X$ except $f$, so $N_e(X)=X-f+e$; moreover $N_e(T)=T$. A geodesic from $X$ to $T$ inserts $e$ at some flip, which $N_e$ maps to an identity step. Hence $d(X-f+e,T)\le d(X,T)-1$, and the reverse inequality is trivial.
\end{proof}

\begin{lemma}[Vertex deletion; cf.~\cite{Pou14}]\label{lem:deletion}
Let $v$ be a vertex with exactly one diagonal $vp$ in $S$ and exactly one diagonal $vq$ in $T$. Let $S-v$ and $T-v$ be the triangulations of the polygon $P-v$ obtained by deleting $v$ together with its diagonal. Then $d(S,T)\le d(S-v,T-v)+2$, with equality if some geodesic from $S$ to $T$ passes through a triangulation that contains neither $vp$ nor $vq$.
\end{lemma}

\begin{proof}
Flipping $vp$ turns $v$ into an ear, and the resulting triangulation consists of $S-v$ and the ear at $v$; similarly for $T$. A geodesic from $S-v$ to $T-v$ lifts to the polygon with the ear at $v$ fixed, which proves the inequality. For the equality, consider the elementary contraction of the boundary edge $\{v-1,v\}$, which identifies $v$ with $v-1$; it maps $S$ to $S-v$ and $T$ to $T-v$. A flip changes the triangle on the boundary edge $\{v-1,v\}$ if and only if its quadrilateral contains both $v-1$ and $v$, and by Lemma~\ref{lem:contraction}(b) such flips become identity steps. In $S$ the triangle on $\{v-1,v\}$ is $(v-1)vp$, because $v$ is not an ear and $vp$ is its only diagonal; in $T$ it is $(v-1)vq$. If a triangulation on the geodesic contains neither $vp$ nor $vq$, then there the third vertex of this triangle differs from both $p$ and $q$, so it changes at least twice along the geodesic. Hence $d(S-v,T-v)\le d(S,T)-2$.
\end{proof}

Finally, we state the theorem of Pournin and Wang, essentially in their words.

\begin{theorem}[Pournin and Wang~{\cite[Theorem~1.1]{PW21}}]\label{thm:PW}
If the three edges of a triangle $\tau$ appear in possibly distinct triangulations along a geodesic path in the flip graph of a convex polygon, then $\tau$ belongs to some triangulation in that path.
\end{theorem}

Here edges may be boundary edges, which are present in every triangulation.

\section{A sub-2 approximation}\label{sec:approx}

Throughout this section, $S$ is the source and $T$ the target triangulation.

\subsection{Exact decomposition}\label{sec:decomp}

The \emph{overlay} of $S$ and $T$ is the graph $G=G(S,T)=S\cup T\cup\partial P$ on the vertices of $P$. Suppose that $S\cap T=\emptyset$. Draw the diagonals of $S$ inside the polygon and those of $T$ as pairwise noncrossing arcs outside it. Then $G$ becomes a simple plane graph in which every face is a triangle, namely a triangle of $S$ or a triangle of $T$: $G$ is a triangulation of the sphere. A $3$-cycle of $G$ is \emph{separating} if it is not a face.

\begin{figure}[t]
\centering
\includegraphics{fig-split.pdf}
\caption{Splitting along a separating triangle $abc$ with $ab,bc\in S\cup\partial P$ (solid) and $ac\in T$ (dashed). The caps $A$, $B$, $C$ lie beyond the sides $ab$, $bc$, $ca$. The first subproblem lives on $Q=C\cup abc$, the second on $Q'=A\cup B\cup abc$.}
\label{fig:split}
\end{figure}

\begin{lemma}[Splitting along a separating triangle]\label{lem:split}
Suppose that $S\cap T=\emptyset$ and that $abc$ is a separating triangle of $G$. After relabelling $a$, $b$, $c$ and exchanging $S$ and $T$ if necessary, $ab,bc\in S\cup\partial P$ and $ac\in T$. Let $A$, $B$, $C$ be the subpolygons cut off by $ab$, $bc$, $ca$ on the sides away from the triangle (a subpolygon cut off by a boundary edge is just that edge), and let $Q=C\cup abc$ and $Q'=A\cup B\cup abc$; see Figure~\ref{fig:split}. Then $Q$ and $Q'$ have fewer vertices than $P$, and
\begin{equation}\label{eq:split}
d(S,T)\;=\;d\bigl(S|_Q,\;T|_C\cup abc\bigr)\;+\;d\bigl(S|_A\cup S|_B\cup abc,\;T|_{Q'}\bigr),
\end{equation}
where the first distance is taken in $\F(Q)$ and the second in $\F(Q')$.
\end{lemma}

Here $X\cup abc$ denotes the triangulation obtained by adding the triangle $abc$ to triangulations of the adjacent subpolygons.

\begin{proof}
Each side of $abc$ is a boundary edge, a diagonal of $S$ or a diagonal of $T$. Not all three sides are in $S\cup\partial P$, since then $abc$ would be a face of $S$, and similarly for $T$. So at least one side is a diagonal of $S$ and one is a diagonal of $T$. If the third side is a boundary edge or a diagonal of $S$, call the side in $T$ $ac$; if it is a diagonal of $T$, exchange $S$ and $T$ first, which is allowed since $d$ is symmetric. The polygon $Q'$ misses the vertices of $C$ other than $a$ and $c$, and there is at least one since $ac$ is a diagonal. If both $ab$ and $bc$ were boundary edges, then $abc$ would be the face of $T$ on the side of $ac$ containing $b$; hence $Q$ also misses at least one vertex.

For the upper bound, first transform $S|_Q$ into $T|_C\cup abc$ inside $Q$, keeping the triangulations of $A$ and $B$ fixed. The result is $S|_A\cup S|_B\cup abc\cup T|_C$; now transform its part in $Q'$ into $T|_{Q'}$, keeping $T|_C$ fixed. This yields $T$.

For the lower bound, let $\gamma=(X_0,\dots,X_d)$ be a geodesic from $S$ to $T$. The sides $ab$ and $bc$ are present at the start and $ac$ at the end, so by Theorem~\ref{thm:PW} the triangle $abc$ is a face of some $X_t$. By Corollary~\ref{cor:convex}(a), applied to the geodesics from $X_0$ to $X_t$ and from $X_t$ to $X_d$, the diagonals among $ab$, $bc$ are present at all times $i\le t$, and $ac$ is present at all times $i\ge t$. Hence every flip before $t$ has its quadrilateral inside $A$, $B$ or $Q$, and every flip after $t$ inside $Q'$ or $C$. Let $\alpha_A,\alpha_B,\alpha_Q$ and $\beta_{Q'},\beta_C$ be the numbers of these flips. The flips in $Q$ before $t$ transform $S|_Q$ into $X_t|_Q=X_t|_C\cup abc$, and the flips in $C$ after $t$, which are also flips of $Q$ that keep $abc$, transform this into $T|_C\cup abc$. So the first distance in~\eqref{eq:split} is at most $\alpha_Q+\beta_C$. Similarly, the flips in $A$ and $B$ before $t$ transform $S|_A\cup S|_B\cup abc$ into $X_t|_{Q'}$, and the flips in $Q'$ after $t$ transform this into $T|_{Q'}$, so the second distance is at most $\alpha_A+\alpha_B+\beta_{Q'}$. Adding up gives $d(S,T)\ge$ the right-hand side of~\eqref{eq:split}.
\end{proof}

We call an instance \emph{irreducible} if $n\ge5$, $S\cap T=\emptyset$, and $G(S,T)$ has no separating triangle.

\begin{lemma}[Decomposition]\label{lem:decomp}
In polynomial time one can compute instances $(S_i,T_i)$ on polygons $P_i$, for $1\le i\le m$, with $\sum_i(|P_i|-3)\le n-3$ and $d(S,T)=\sum_i d(S_i,T_i)$, each of which has at most four vertices or is irreducible. Flip sequences for the instances $(S_i,T_i)$ can be combined in polynomial time into a flip sequence from $S$ to $T$ whose length is the sum of their lengths. Moreover, the overlay of an irreducible instance contains no $K_4$.
\end{lemma}

\begin{proof}
Split recursively along common diagonals, using Corollary~\ref{cor:convex}(a), and along separating triangles, using Lemma~\ref{lem:split}; separating triangles can be found by brute force. Splitting along a common diagonal produces two polygons with $(n_1-3)+(n_2-3)=n-4$, and splitting along a separating triangle produces $Q$ and $Q'$ with $(|Q|-3)+(|Q'|-3)=n-3$, since $|Q|+|Q'|=n+3$. Discarding triangles, the recursion therefore produces at most $n-3$ instances. Flip sequences combine as in the proof of Lemma~\ref{lem:split}: for a separating triangle, the sequence for $Q$ comes first. Finally, suppose that the overlay of an irreducible instance contains a $K_4$. As a plane graph, this $K_4$ has four triangular faces, and a fifth vertex lies inside one of them, which is then a separating triangle of $G$.
\end{proof}

Since instances with at most four vertices are solved exactly, Theorem~\ref{thm:approx} follows from Lemma~\ref{lem:decomp} once we have an algorithm with ratio $2048/1025$ for irreducible instances.

\subsection{Geodesics of irreducible instances}\label{sec:geodesics}

Fix an irreducible instance with $n$ vertices, let $k=n-3$, and write $d(S,T)=k+r$. Fix a geodesic $\gamma=(S=X_0,X_1,\dots,X_d=T)$. A diagonal is \emph{temporary} if it belongs to neither $S$ nor $T$. By Corollary~\ref{cor:convex}, exactly $r$ temporary diagonals occur on $\gamma$, and exactly $r$ flips insert a temporary diagonal and $r$ flips remove one.

The \emph{faces} of a flip are the four triangles spanned by its four vertices: the two triangles it destroys and the two it creates. Each of the six vertex pairs of a flip is an edge just before or just after the flip. Since $G$ contains no $K_4$ (Lemma~\ref{lem:decomp}), at least one of these pairs is not an edge of $G$; we call such a pair a \emph{temporary pair} of the flip. It is a temporary diagonal, and the two faces of the flip that contain it are triangles of neither $S$ nor $T$.

\paragraph{Marks.}
Because $S$ and $T$ share no diagonal and every triangle has a diagonal side when $n\ge4$, $S$ and $T$ share no triangle. Hence every triangle of $S$ is destroyed and every triangle of $T$ is created along $\gamma$. We \emph{mark} each triangle of $S$ at the flip where it is destroyed for the first time, and each triangle of $T$ at the flip where it is created for the last time. There are $2(n-2)=2k+2$ marks, each sitting on a face of a flip, and the faces that contain a temporary pair carry no mark. Hence every flip carries at most two marks. Let $b_0$ and $b_1$ be the numbers of flips with no mark and with one mark, let $b_=$ be the number of flips with two marks of the same kind (two source marks or two target marks), and let $M$ be the number of \emph{mixed} flips, which carry one source mark and one target mark.

\begin{lemma}\label{lem:marks}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item $2b_0+b_1=2r-2$; in particular $r\ge1$.
\item $b_=\le 2r$.
\item A mixed flip changes the triangle on some boundary edge $uv$ from a triangle $puv$ of $S$ to a triangle $quv$ of $T$, and $pq$ is its only temporary pair. On $\gamma$, the triangle on $uv$ changes only at this flip. In particular, distinct mixed flips have distinct boundary edges.
\item $n-M\le 3r+1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) We have $b_0+b_1+b_=+M=k+r$ and $b_1+2b_=+2M=2k+2$; subtract twice the first equation from the second.

(b) If a flip carries two source marks, the two triangles it destroys belong to $S$, so the four sides of its quadrilateral and the removed diagonal are edges of $G$. Its temporary pair is therefore the inserted diagonal: the flip inserts a temporary diagonal, and there are at most $r$ such flips. Symmetrically, a flip with two target marks removes a temporary diagonal.

(c) A destroyed face and a created face of a flip share exactly one side $uv$. For a mixed flip, $uv$ is a side of a triangle of $S$ and of a triangle of $T$, so $uv\in(S\cup\partial P)\cap(T\cup\partial P)=\partial P$. Let $p$ and $q$ be the third vertices of the marked faces $puv\in S$ and $quv\in T$. The pairs $pu,pv$ are edges of $S\cup\partial P$, and $qu,qv$ are edges of $T\cup\partial P$, so $pq$ is the only temporary pair. The triangle $puv$ is present from the start until this flip, where it is destroyed for the first time, and $quv$ is present from this flip until the end, since it is created here for the last time. So this is the only flip of $\gamma$ that changes the triangle on $uv$.

(d) By (c), $M\le n$, and by (a) and (b),
$n-M=n-(k+r-b_0-b_1-b_=)=3-r+(b_0+b_1)+b_=\le 3-r+(2r-2)+2r=3r+1$, using $b_0+b_1\le 2b_0+b_1$.
\end{proof}

\paragraph{Mixed paths.}
Let $\Gamma$ be the multigraph on the flips of $\gamma$ with one edge $ff'$ for every triangle that is created at a flip $f$ and destroyed next at a flip $f'$. A destroyed face of a flip is unmatched in $\Gamma$ exactly when it has been present since the start, that is, when it is a triangle of $S$ destroyed for the first time; a created face is unmatched exactly when it is a triangle of $T$ created for the last time. Hence the degree of a flip in $\Gamma$ is four minus its number of marks.

A vertex is \emph{simple} if it is incident to exactly one diagonal of $S$ and exactly one diagonal of $T$.

\begin{lemma}\label{lem:paths}
The subgraph of $\Gamma$ induced by the mixed flips is a disjoint union of $\kappa\le 5r-3$ paths. If such a path consists of $\ell$ mixed flips, then their boundary edges form a path $w_0w_1\cdots w_\ell$ of consecutive boundary edges, all these flips have the same pair $(p,q)$ in Lemma~\ref{lem:marks}(c), and the $\ell-1$ interior vertices $w_1,\dots,w_{\ell-1}$ are simple, with diagonals $w_ip\in S$ and $w_iq\in T$.
\end{lemma}

\begin{proof}
Consider a mixed flip with boundary edge $uv$ and pair $(p,q)$. Its unmarked faces are $pqu$ and $pqv$, one destroyed and one created, so it has degree two in $\Gamma$. Suppose that two mixed flips $f$ and $f'$ are joined in $\Gamma$ through a face $\tau$. The face $\tau$ contains the unique temporary pair of each of them, and its other two pairs are edges of $G$; so $f$ and $f'$ have the same temporary pair $\{p,q\}$, and $\tau=pqw$ for a vertex $w$ that is an endpoint of both boundary edges. Moreover, $p$ is the apex in $S$ for both flips. Otherwise $wp$ and $wq$ would both be edges of $(S\cup\partial P)\cap(T\cup\partial P)=\partial P$, so the two boundary edges at $w$ would end at $p$ and $q$, which is impossible because the boundary edge of $f$ contains $w$ but neither $p$ nor $q$.

Since every mixed flip has degree two in $\Gamma$, each component of the induced subgraph is a path or a cycle, possibly a cycle of length two formed by a double edge. Along a component, the boundary edges of adjacent flips share an endpoint and are distinct by Lemma~\ref{lem:marks}(c), and all flips of the component have the same pair $(p,q)$; so the boundary edges form a trail in the boundary cycle that avoids $p$ and $q$. Such a trail is a path in the boundary cycle and cannot close up. Hence every component is a path, and its boundary edges are consecutive. Every component sends exactly two edges of $\Gamma$ to flips that are not mixed. The flips that are not mixed have total degree $4b_0+3b_1+2b_=$ in $\Gamma$, so by Lemma~\ref{lem:marks}(a),(b),
\[ 2\kappa\;\le\;4b_0+3b_1+2b_=\;=\;2(b_0+b_1)+(2b_0+b_1)+2b_=\;\le\;2(2r-2)+(2r-2)+4r\;=\;10r-6. \]
Finally, let $w_i$ be an interior vertex of a path. The triangles $pw_{i-1}w_i$ and $pw_iw_{i+1}$ of $S$ share the side $pw_i$ and fill the angle of $P$ at $w_i$, and $pw_i$ is a diagonal because $p\notin\{w_{i-1},w_{i+1}\}$. So $w_ip$ is the only diagonal of $S$ at $w_i$, and similarly $w_iq$ is the only diagonal of $T$ at $w_i$.
\end{proof}

\paragraph{Runs.}
If $u$ and $u+1$ are both simple, then the triangle of $S$ on the boundary edge $\{u,u+1\}$ has a third vertex $x\notin\{u-1,u+2\}$, since neither $u$ nor $u+1$ is an ear of $S$; so $ux$ and $(u+1)x$ are the diagonals of $S$ at $u$ and $u+1$. The same holds for $T$. Hence consecutive simple vertices have the same \emph{apex} in $S$ and the same apex in $T$. A \emph{run} is a maximal set $R$ of cyclically consecutive simple vertices, $R=\{v_1,\dots,v_L\}$ in counterclockwise order. It has an apex $p_R$ in $S$ and an apex $q_R\ne p_R$ in $T$, and its \emph{outer neighbours} $v_0$ and $v_{L+1}$ are not simple. Repeating the argument above at the boundary edges $v_0v_1$ and $v_Lv_{L+1}$ shows that
\begin{equation}\label{eq:runfans}
p_Rv_iv_{i+1}\in S\quad\text{and}\quad q_Rv_iv_{i+1}\in T\qquad\text{for }0\le i\le L.
\end{equation}
The apices are not simple: if $p_R$ had only one diagonal in $S$, then $L=1$ and $p_Rv_0$, $p_Rv_2$ would be boundary edges, so $n=4$. Also $p_R,q_R\notin\{v_0,v_{L+1}\}$, because $p_Rv_1$ and $q_Rv_1$ are diagonals.

\begin{lemma}[Structure lemma]\label{lem:structure}
In an irreducible instance with $d(S,T)=k+r$, the number $\nu$ of non-simple vertices satisfies $\nu\le 8r-2$. Moreover, for every $\theta\ge0$,
\[ W_\theta\;:=\;\sum_{R\text{ run}}\bigl(|R|-\theta\bigr)_+\;\ge\;k+2-3r-(\theta+1)(5r-3), \]
where $z_+=\max(z,0)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:paths}, the interior vertices of the $\kappa$ mixed paths are simple. Different paths have disjoint sets of boundary edges and hence disjoint sets of interior vertices, so there are at least $\sum_\pi(\ell_\pi-1)=M-\kappa$ simple vertices. By Lemmas~\ref{lem:marks}(d) and~\ref{lem:paths}, $\nu\le n-M+\kappa\le(3r+1)+(5r-3)$. The interior vertices of a mixed path are consecutive simple vertices, so they lie in a single run. Therefore $|R|\ge\sum_{\pi\subseteq R}(\ell_\pi-1)$ for every run $R$, where the sum is over the paths whose interior lies in $R$, and $(|R|-\theta)_+\ge\sum_{\pi\subseteq R}(\ell_\pi-1-\theta)$. A path with empty interior has $\ell_\pi-1-\theta\le0$. Summing over all runs therefore gives $W_\theta\ge\sum_\pi(\ell_\pi-1-\theta)=M-(\theta+1)\kappa\ge(n-3r-1)-(\theta+1)(5r-3)$.
\end{proof}

Lemma~\ref{lem:structure} is tight for $r=1$: irreducible instances with $r=1$ and six non-simple vertices exist.

\subsection{Types of runs and the order of switches}\label{sec:types}

\begin{figure}[t]
\centering
\includegraphics{fig-sweep.pdf}
\caption{Transferring a run $v_1,\dots,v_L$ (here $L=5$) once the triangle $pqv_L$ is present. Solid lines are diagonals of $S$, dashed lines diagonals of $T$. Each of the $L-1$ flips removes a diagonal $pv_i$ of $S$ and inserts a diagonal $qv_{i-1}$ of $T$; the last flip creates the triangle $pqv_1$. A fan route spends about two flips per run vertex.}
\label{fig:sweep}
\end{figure}

Choose a non-simple vertex $z$ and relabel the vertices $0,1,\dots,n-1$ in counterclockwise order starting right after $z$, so that $z=n-1$. Every run is then an interval of labels, and its apices lie outside it. The \emph{type} of a run $R$ is the relative order of $p_R$, $q_R$ and $R$; writing $w$ for the run, there are six types $pqw$, $wpq$, $qwp$, $qpw$, $pwq$, $wqp$. The first three are cyclic rotations of each other, and reversing the labels maps them to the last three.

The next lemma is applied after each selected run has been contracted to a single vertex. A \emph{linearly ordered} polygon is one whose vertices are labelled $0,\dots,s-1$ in boundary order. Two chords $\{a,b\}$ and $\{c,d\}$ with $a<b$ and $c<d$ cross exactly when $a<c<b<d$ or $c<a<d<b$.

\begin{lemma}[Order of switches]\label{lem:order}
Let $(w_i,p_i,q_i)_{i\in I}$ be triples of distinct vertices of a linearly ordered polygon, all of the same type, such that the $w_i$ are pairwise distinct and none of them equals any $p_j$ or $q_j$; the red chords $w_ip_i$ are pairwise compatible; and the blue chords $w_iq_i$ are pairwise compatible. Order $I$ by increasing $w_i$ if the type is $pqw$, $wpq$ or $qwp$, and by decreasing $w_i$ otherwise. Then the blue chord of $i$ and the red chord of $j$ are compatible whenever $i$ precedes $j$. Consequently, for every initial segment $I'$ of this order, the set
\[ F(I')\;=\;\{w_iq_i: i\in I'\}\cup\{w_jp_j: j\in I\setminus I'\} \]
is pairwise compatible, and if $i$ is the first element after $I'$, then the three sides of the triangle $w_ip_iq_i$ are compatible with every chord of $F(I')\setminus\{w_ip_i\}$.
\end{lemma}

\begin{proof}
By reversal it suffices to treat the first three types, with $w_i<w_j$. For type $pqw$, the blue chord $q_iw_i$ and the red chord $p_jw_j$ cross only if $q_i<p_j<w_i<w_j$; but then $p_i<q_i<p_j<w_i<w_j$, and the red chords $p_iw_i$ and $p_jw_j$ cross. For type $wpq$, the chords $w_iq_i$ and $w_jp_j$ cross only if $w_i<w_j<q_i<p_j$; but then $q_j>p_j>q_i$, and the blue chords $w_iq_i$ and $w_jq_j$ cross. For type $qwp$, the intervals $[q_i,w_i]$ and $[w_j,p_j]$ are disjoint, so the chords do not cross.

The compatibility of $F(I')$ follows. Let $i$ be the first element after $I'$ and $E=F(I')\setminus\{w_ip_i\}$. The chords $w_ip_i$ and $w_iq_i$ are compatible with $E$ by the first part. A chord of $E$ crossing $p_iq_i$ would enter the triangle $w_ip_iq_i$ through the side $p_iq_i$; since no vertex lies inside the triangle, it would have to cross $w_ip_i$ or $w_iq_i$, or end at $w_i$. The first two are excluded, and no chord of $E$ ends at $w_i$, because the endpoints of the chords in $E$ are the vertices $w_j$ with $j\ne i$ and the vertices $p_j,q_j$.
\end{proof}

\subsection{Collapsing the instance}\label{sec:collapse}

We now fix the threshold $\theta=184$. A run is \emph{heavy} if $|R|>\theta$. For each of the six types, add up $|R|-\theta$ over the heavy runs of that type, and let $\cJ$ be the set of heavy runs of a type with the largest sum, so that
\begin{equation}\label{eq:sixth}
\sum_{R\in\cJ}\bigl(|R|-\theta\bigr)\;\ge\;\tfrac16\,W_\theta.
\end{equation}
Let $g=|\cJ|$, and let $U$ be the set of simple vertices that do not belong to runs in $\cJ$.

\begin{lemma}[Removing the other simple vertices]\label{lem:ears}
There are a polygon $P'=P-U$, triangulations $S'$ and $T'$ of $P'$, and a set $E$ of diagonals of $P$ such that $S'\cup E$ and $T'\cup E$ are triangulations of $P$ with
\[ d(S,\,S'\cup E)\le|U|\quad\text{and}\quad d(T,\,T'\cup E)\le|U|, \]
and such that $S'$ and $T'$ still contain the triangles~\eqref{eq:runfans} of every run in $\cJ$. Any flip sequence from $S'$ to $T'$ in $\F(P')$ is a flip sequence from $S'\cup E$ to $T'\cup E$ in $\F(P)$.
\end{lemma}

\begin{proof}
Process the vertices of $U$ in a fixed order, maintaining a polygon (initially $P$) with triangulations derived from $S$ and $T$. Throughout, every remaining vertex $u\in U$ has at most one diagonal in the current triangulation derived from $S$, and if it has one, it goes to the apex of $u$ in $S$; similarly for $T$. To process $u$, flip its diagonal if it has one, which turns $u$ into an ear, and delete $u$; its ear diagonal, which joins the current neighbours of $u$, becomes a boundary edge of the smaller polygon. Do the same on the side of $T$. This costs at most one flip on each side. The only diagonal created in this step, the ear diagonal of $u$, becomes a boundary edge of the smaller polygon, so no remaining vertex gains a diagonal; other diagonals may turn into boundary edges, which only lowers degrees. So the invariant is maintained. Since both sides are processed in the same order, the ear diagonals cut off at each step are the same on both sides; let $E$ be the set of these diagonals. The triangles~\eqref{eq:runfans} of a selected run are untouched, because the flips only affect triangles containing a deleted vertex, while the run, its outer neighbours and its apices are never deleted.
\end{proof}

\paragraph{Contracting the selected runs.}
Let $\psi$ be the contraction of $P'$ that maps each run $R\in\cJ$ to a single vertex $w_R$, and let $\Pp$ be the resulting polygon, with $S''=\psi(S')$ and $T''=\psi(T')$. Then
\[ m\;:=\;|\Pp|\;=\;\nu+g. \]
By~\eqref{eq:runfans}, $w_R$ has exactly one diagonal in $S''$, the \emph{red chord} $w_Rp_R$, and exactly one in $T''$, the \emph{blue chord} $w_Rq_R$; the outer neighbours of $R$ are the boundary neighbours of $w_R$. We call $\Delta_R=w_Rp_Rq_R$ the \emph{switch triangle} of $R$.

A \emph{frozen set} is a set $F$ that contains, for every $R\in\cJ$, exactly one of the chords $w_Rp_R$ and $w_Rq_R$. Let $Y$ be a triangulation of $\Pp$ that contains a frozen set $F$. For $R\in\cJ$ with outer neighbours $v_0$, $v_{L+1}$ and frozen chord $w_Rx\in F$, the chord $w_Rx$ divides the triangles of $Y$ at $w_R$ into those between $w_Rv_0$ and $w_Rx$ and those between $w_Rx$ and $w_Rv_{L+1}$. The \emph{lift} $\lambda_F(Y)$ is obtained by replacing $w_R$ by $v_1$ in the first group of triangles and by $v_L$ in the second group, and adding the triangles $xv_iv_{i+1}$ for $1\le i<L$, for every $R\in\cJ$.

\begin{lemma}[Lifting]\label{lem:lift}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item $\lambda_F(Y)$ is a triangulation of $P'$.
\item If $Y$ and $Y'$ are adjacent and both contain $F$, then $\lambda_F(Y)$ and $\lambda_F(Y')$ are adjacent.
\item $\lambda_F(S'')=S'$ if $F$ consists of the red chords, and $\lambda_F(T'')=T'$ if $F$ consists of the blue chords.
\item Suppose that $w_Rp_R\in F$ and that $Z\supseteq F$ contains the switch triangle $\Delta_R$. Let $F'=F-w_Rp_R+w_Rq_R$. Then $d\bigl(\lambda_F(Z),\lambda_{F'}(Z)\bigr)\le|R|-1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The triangles of $Y$ at $w_R$ form a fan around $w_R$ from $v_0$ to $v_{L+1}$. After the replacement, the first group forms a fan around $v_1$ from $v_0$ to $x$, the second a fan around $v_L$ from $x$ to $v_{L+1}$, and the added triangles triangulate the polygon $xv_1v_2\cdots v_L$; together they tile the region that replaces the fan around $w_R$.

(b) The flip does not touch the frozen chords, so for every $R$ its quadrilateral lies on one side of $w_Rx$; the lift replaces $w_R$ consistently in both triangles of the quadrilateral, before and after the flip, and leaves all other triangles unchanged.

(c) In $S''$ the triangles at $w_R$ are $w_Rv_0p_R$ and $w_Rp_Rv_{L+1}$, which lift to $v_1v_0p_R$ and $v_Lp_Rv_{L+1}$; together with the added triangles $p_Rv_iv_{i+1}$ this is exactly~\eqref{eq:runfans}, and $S''$ and $S'$ agree elsewhere. The same holds for $T''$.

(d) Write $p=p_R$, $q=q_R$ and $L=|R|$. The triangulations $\lambda_F(Z)$ and $\lambda_{F'}(Z)$ differ only in the triangle $\Delta_R$, which lies between $w_Rp$ and $w_Rq$, and in the added triangles. Suppose that $q$ lies on the side of $w_Rp$ towards $v_{L+1}$; the other case is symmetric. Then $\Delta_R$ lifts to $v_Lpq$ under $\lambda_F$ and to $v_1pq$ under $\lambda_{F'}$. Hence both lifts triangulate the polygon with vertices $p,v_1,\dots,v_L,q$ in the same way outside it; inside it, $\lambda_F(Z)$ is the fan at $p$ and $\lambda_{F'}(Z)$ is the fan at $q$. Since $p$ and $q$ are adjacent in this $(L+2)$-gon, $L-1$ flips transform one fan into the other (Figure~\ref{fig:sweep}).
\end{proof}

\subsection{Frozen chords and normalized walks}\label{sec:frozen}

Order $\cJ=\{R_1,\dots,R_g\}$ as in Lemma~\ref{lem:order}, applied in $\Pp$ to the triples $(w_R,p_R,q_R)$; the red chords are compatible as diagonals of $S''$, and the blue chords as diagonals of $T''$. Write $w_i,p_i,q_i,\Delta_i$ for $w_{R_i},p_{R_i},q_{R_i},\Delta_{R_i}$, and let
\[ F^{(i)}\;=\;\{w_jq_j: j\le i\}\cup\{w_jp_j: j>i\}\qquad(0\le i\le g). \]
For a pairwise compatible set $F$ of diagonals, let $N_F$ be the composition of the normalizations $N_e$, $e\in F$, in a fixed global order of all diagonals. By Lemma~\ref{lem:norm}, $N_F(X)$ contains $F$ and every diagonal of $X$ that is compatible with all of $F$, $N_F(X)=X$ if $F\subseteq X$, and $N_F$ maps adjacent triangulations to equal or adjacent ones.

\begin{lemma}[Normalized walks]\label{lem:normwalk}
Let $\omega=(Y_0,\dots,Y_\ell)$ be a walk in $\F(\Pp)$ with $Y_0=S''$ and $Y_\ell=T''$, and let $0\le t_1\le\dots\le t_g\le\ell$ be times such that $Y_{t_i}$ contains the triangle $\Delta_i$. Then there are walks $\omega_0,\dots,\omega_g$ of total length at most $\ell$ such that every triangulation of $\omega_i$ contains $F^{(i)}$, $\omega_0$ starts at $S''$, $\omega_g$ ends at $T''$, and for $1\le i\le g$ the walk $\omega_{i-1}$ ends and $\omega_i$ starts at the same triangulation $Z_i$, which contains $\Delta_i$.
\end{lemma}

\begin{proof}
Put $t_0=0$ and $t_{g+1}=\ell$, and let $\omega_i$ be the image of $(Y_{t_i},\dots,Y_{t_{i+1}})$ under $N_{F^{(i)}}$. The total length is at most $\ell$, and $\omega_0$ starts at $N_{F^{(0)}}(S'')=S''$ and $\omega_g$ ends at $N_{F^{(g)}}(T'')=T''$, because the red chords lie in $S''$ and the blue chords in $T''$. Fix $1\le i\le g$, let $E=F^{(i)}\setminus\{w_iq_i\}=F^{(i-1)}\setminus\{w_ip_i\}$, and let $N_E$ be the composition over $E$ in the induced order. By Lemma~\ref{lem:order}, the sides of $\Delta_i$ are compatible with every chord of $E$. While $N_{F^{(i-1)}}$ is applied to $Y_{t_i}$, the chord $w_ip_i$ is therefore present at every stage, so its own normalization acts as the identity, and $N_{F^{(i-1)}}(Y_{t_i})=N_E(Y_{t_i})$. In the same way $N_{F^{(i)}}(Y_{t_i})=N_E(Y_{t_i})$. This common triangulation $Z_i$ contains the three sides of $\Delta_i$, hence the face $\Delta_i$.
\end{proof}

\subsection{A tour through the switch triangles}\label{sec:tour}

\begin{lemma}[Tour]\label{lem:tour}
Let $\Pi$ be a convex polygon with vertices $0,1,\dots,s-1$ in boundary order, and let $\Delta_1,\dots,\Delta_g$ be triangles $\Delta_i=w_ip_iq_i$ such that $w_1<w_2<\dots<w_g<s-1$, the chords $w_ip_i$ are pairwise compatible, and the chords $w_iq_i$ are pairwise compatible. Then there is a walk in $\F(\Pi)$ of length at most $118g+21(s-1)$ that passes through triangulations $X_1,\dots,X_g$, in this order, with $\Delta_i\in X_i$. The same holds for the reverse order.
\end{lemma}

\begin{proof}
For the reverse order, traverse the children from right to left in the walk below. A \emph{gap} is a boundary edge $[v,v+1]$ with $0\le v\le s-2$; there are $s-1$ gaps, and the boundary edge $\{s-1,0\}$ is the \emph{base}.

\emph{Bisection.} Consider the tree of intervals whose root is $[0,s-1]$, in which an interval $[l,r]$ with $r-l\ge2$ has the two children $[l,h]$ and $[h,r]$ with $h=\lfloor(l+r)/2\rfloor$, and a single gap $[l,l+1]$ has itself as its only child; we stop at depth $H=\lceil\log_2(s-1)\rceil$, where all intervals are single gaps. At depth $\delta$ there are at most $2^\delta$ intervals, and they partition the gaps. An interval \emph{owns} a vertex $v\le s-2$ if it contains the gap $[v,v+1]$, and it owns $s-1$ if it contains the last gap; so the intervals at each depth also partition the vertices. Every vertex $v$ is an endpoint of the gap that owns it.

\emph{Blocks.} At depth $\delta$, the \emph{block} of an interval $I$ consists of the triangles $\Delta_i$ with $w_i$ owned by $I$. The \emph{active intervals} of a nonempty block $B$ are the intervals at depth $\delta$ that own a vertex of some triangle in $B$; let $a_B$ be their number. Since the $w_i$ are distinct and differ from $s-1$, each leaf block contains at most one triangle, and visiting the leaves from left to right visits the triangles in increasing order of $w_i$. If $B'$ is a child block of $B$, every active interval of $B'$ is a child of an active interval of $B$.

\emph{Triangulations at blocks.} For an interval $[l,r]$, the \emph{midpoint triangulation} $M[l,r]$ of the polygon on $l,l+1,\dots,r$ is empty if $r=l+1$, and otherwise consists of the triangle $lhr$ with $h=\lfloor(l+r)/2\rfloor$ together with $M[l,h]$ and $M[h,r]$. For a nonempty block $B$, let $C_B$ be the polygon whose vertices are $0$, $s-1$ and the endpoints of the active intervals of $B$. A triangulation $X$ \emph{represents} $B$ if it contains the fan of $C_B$ at $0$ and, for every active interval $[l,r]$ of $B$, the triangulation $M[l,r]$ of the subpolygon cut off by $lr$; elsewhere $X$ is arbitrary. The midpoint triangulation $M[0,s-1]$ of $\Pi$ represents the root block.

\emph{Transitions.} Let $X$ represent $B$ and let $B'$ be a nonempty child block. First, for every active interval $[l,r]$ of $B$ whose midpoint $h$ is an endpoint of an active interval of $B'$, flip $lr$ to $0h$; the quadrilateral is $0lhr$, because $0lr$ is a triangle of the fan of $C_B$ and $lhr$ is a triangle of $M[l,r]$. If $l=0$, the diagonal $0h$ is already present and no flip is needed. This costs at most $a_B$ flips and yields the fan at $0$ of the enlarged central polygon. Second, delete from the central polygon the vertices that are not vertices of $C_{B'}$, all of which are endpoints of active intervals of $B$, so there are at most $2a_B$ of them. Between two consecutive remaining vertices $a<b$ with $a>0$, flip the spokes from $0$ to the deleted vertices $c_1<\dots<c_t$ in $(a,b)$ in this order; each flip of $0c_j$ creates $ac_{j+1}$ (with $c_{t+1}=b$), and the last one creates $ab$. If $a=0$, the chord $0b$ is already present. This costs at most $2a_B$ flips. None of these flips touches the subpolygons of the active intervals of $B'$, whose interiors contain no vertex of the central polygons, so the result represents $B'$. A transition costs at most $3a_B$ flips, and we return from $B'$ to $B$ by reversing it.

\emph{Leaves.} A leaf block contains a single triangle $\Delta_i$, whose vertices are endpoints of the at most three active gaps. So $C_B$ has at most $8$ vertices, including $w_i$, $p_i$ and $q_i$. Since $d(F_0,Y)\le |C_B|-3\le5$ for every triangulation $Y$ of $C_B$, we can move from the fan of $C_B$ at $0$ to a triangulation of $C_B$ that contains $\Delta_i$ and back with at most $10$ flips, without touching the rest of $\Pi$.

\emph{The walk.} Traverse the tree of blocks depth-first, children from left to right, starting from $M[0,s-1]$: at a nonempty block, perform the transition to each nonempty child, recurse, and return. Every internal block has at most two nonempty children, each costing at most $2\cdot3a_B$ flips, so the walk has length at most $12\sum_B a_B+10g$, where the sum is over the internal blocks.

\emph{Counting active intervals.} Fix a depth $\delta$ with intervals $I_1,\dots,I_j$, $j\le2^\delta$. Draw the chords $w_ip_i$ inside the boundary cycle of $\Pi$ and the chords $w_iq_i$ outside it; this gives a planar graph. Contract the vertices owned by each $I_t$, which are consecutive, to a single vertex, and delete loops and parallel edges. The result is a simple planar graph on $j$ vertices with at most $3j$ edges. A block counts its own interval as active, and any other active interval of the block $I_t$ owns $p_i$ or $q_i$ for some triangle with $w_i$ owned by $I_t$, so it is joined to $I_t$ in the contracted graph. Every edge of the contracted graph is counted in this way at most twice, once from each end, so the sum of $a_B$ over the blocks at depth $\delta$ is at most $j+6j\le7\cdot2^\delta$. Trivially, it is also at most $3g$. Summing $\min(7\cdot2^\delta,3g)$ over the internal depths $0\le\delta\le H-1$, with the bound $3g$ for the last three depths and $7\cdot 2^\delta$ for the others, gives at most
\[ 9g+7\cdot2^{H-3}\;<\;9g+\tfrac74(s-1), \]
because $2^{H-1}<s-1$. The walk therefore has length at most $12\bigl(9g+\tfrac74(s-1)\bigr)+10g=118g+21(s-1)$.
\end{proof}

\subsection{The algorithm and the proof of Theorem~\ref{thm:approx}}\label{sec:algorithm}

For an irreducible instance, the algorithm computes two flip sequences and returns the shorter one. The first is the fan route through a vertex $v$ maximizing $\deg_S(v)+\deg_T(v)$, of length at most $2k$ by~\eqref{eq:fan}. The second is constructed as follows.

\begin{enumerate}[label=\arabic*.,leftmargin=2em]
\item Compute the simple vertices, the runs with their apices, a non-simple vertex $z$, the types, and the set $\cJ$ of selected runs. If $\cJ=\emptyset$, return the fan route.
\item Remove the vertices of $U$ as in Lemma~\ref{lem:ears} and contract the runs of $\cJ$, obtaining $\Pp$, $S''$ and $T''$. Order $\cJ$ as in Lemma~\ref{lem:order}.
\item Let $\Pi$ be the convex polygon on the vertices $\{w_R,p_R,q_R: R\in\cJ\}\cup\{z\}$ of $\Pp$, in boundary order starting after $z$. Then $s=|\Pi|\le3g+1$ and $z=s-1$ is not a vertex $w_R$. Apply Lemma~\ref{lem:tour} to the switch triangles, in the order of step~2, and embed the walk into $\F(\Pp)$ by fixing a triangulation of every subpolygon of $\Pp$ cut off by a boundary edge of $\Pi$. Precede it by a fan route from $S''$ to its first triangulation and follow it by a fan route from its last triangulation to $T''$. This gives a walk $\omega$ from $S''$ to $T''$ of length at most $4(m-3)+181g$ that contains the switch triangles in the required order.
\item Normalize $\omega$ by Lemma~\ref{lem:normwalk}, lift the walks $\omega_i$ by $\lambda_{F^{(i)}}$, and insert at each $Z_i$ the sweep of Lemma~\ref{lem:lift}(d). By Lemma~\ref{lem:lift}, this is a walk from $S'$ to $T'$ in $\F(P')$.
\item Precede and follow it by the ear removals of Lemma~\ref{lem:ears}.
\end{enumerate}

\begin{lemma}\label{lem:length}
If $\cJ\ne\emptyset$, the second flip sequence has length at most $2k-6+2\nu-\sum_{R\in\cJ}(|R|-184)$.
\end{lemma}

\begin{proof}
Write $\Lambda=\sum_{R\in\cJ}|R|$. The number of simple vertices is $n-\nu$, so $|U|=n-\nu-\Lambda$. The ear removals cost at most $2|U|$, the walk $\omega$ at most $4(m-3)+181g$ with $m=\nu+g$, and the sweeps $\Lambda-g$. In total,
\[ 2(n-\nu-\Lambda)+4(\nu+g-3)+181g+\Lambda-g\;=\;2n-12+2\nu-\sum_{R\in\cJ}\bigl(|R|-184\bigr), \]
and $2n-12=2k-6$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:approx}]
By Lemma~\ref{lem:decomp}, it suffices to consider an irreducible instance with $d(S,T)=k+r$. We claim that the algorithm returns a flip sequence of length at most
\[ \min\Bigl\{2k,\;\tfrac{11}{6}k+\tfrac{512}{3}r\Bigr\}. \]
If $\cJ\ne\emptyset$, then Lemmas~\ref{lem:length} and~\ref{lem:structure}, together with~\eqref{eq:sixth}, give the length bound
\[ 2k-6+2(8r-2)-\tfrac16\bigl(k+2-3r-185(5r-3)\bigr)\;=\;\tfrac{11}{6}k+\tfrac{512}{3}r-\tfrac{617}{6}. \]
If $\cJ=\emptyset$, then $W_{184}=0$, so $k+557-928r\le0$ by Lemma~\ref{lem:structure}, and then $\frac{11}{6}k+\frac{512}{3}r\ge 2k$; the fan route suffices. This proves the claim. The ratio of the claimed bound to $k+r$ is increasing in $r$ as long as the second term is the minimum, which is the case for $r\le k/1024$; for larger $r$ it is decreasing. At $r=k/1024$ both terms are equal and the ratio is $2/(1+1/1024)=2048/1025$. All steps take polynomial time.
\end{proof}

\begin{remark}[Constants]\label{rem:constants}
Suppose that the selected runs carry a fraction $\phi$ of the weight $W_\theta$, where the threshold $\theta$ equals the cost per switch of the tour and joins. The argument above then gives the ratio $2/(1+x)$ with $x=\phi/(16+\phi(5\theta+8))$; here $\phi=1/6$ and $\theta=184$ give $x=1/1024$. The term $16$ comes from the two fan routes in the contracted polygon, which cost $2\nu\le 16r$ more than a single one. Even with $\theta=0$ the ratio would only improve to about $1.981$ for $\phi=1/6$ and to $1.92$ for $\phi=1$, so the selection of a single type and the joins are the main bottlenecks. Using only $\#\text{runs}\le\nu$ instead of the mixed paths in Lemma~\ref{lem:structure} gives $W_\theta\ge n-(\theta+1)\nu$ and the slightly weaker ratio $3152/1577$.
\end{remark}

\begin{remark}[Why the tour must be linear]
A tour that spends $\Theta(\log g)$ flips per switch, as a naive divide-and-conquer would, forces a threshold $\theta=\Theta(\log n)$ and only yields a ratio of the form $2-\Theta(1/\log k)$. Constant cost per switch is what makes the improvement a constant. Note also that the switches cannot in general be performed simultaneously: there are irreducible instances with several heavy runs of a single type whose switch triangles pairwise cross.
\end{remark}

\section{An exact algorithm in time \texorpdfstring{$O(3.989^n)$}{O(3.989\^{}n)}}\label{sec:exact}

Throughout this section, $N=n-2$, so that $P$ has $C_N$ triangulations. For triangulations $R$ and $U$, $c_R(U)=|R\cap U|$ is the number of diagonals they share. A vertex is \emph{simple} if it has exactly one diagonal in $S$ and exactly one in $T$; let $J$ be the set of simple vertices and $g=|J|$. For $v\in J$, let $vp_v\in S$ and $vq_v\in T$ be its diagonals. We fix
\[ \alpha=0.0097. \]

\subsection{Overview}\label{sec:exact-overview}

For $n<12$ we use breadth-first search. Otherwise we distinguish three regimes.
\begin{enumerate}[label=(\Alph*),leftmargin=2.2em]
\item If $e(S)\ge\alpha n$ or $e(T)\ge\alpha n$, we force ears of the target (Section~\ref{sec:regimeA}).
\item Otherwise, if $g\ge\alpha n$, we use a deletion recurrence (Section~\ref{sec:regimeB}).
\item Otherwise, we run a pruned breadth-first search (Section~\ref{sec:regimeC}).
\end{enumerate}
In each regime the algorithm computes $d(S,T)$ and a geodesic. Regimes~(A) and~(B) take time and space $\Ostar\bigl((4(3/4)^\alpha)^n\bigr)$, and regime~(C) takes time and space $\Ostar(3.98892^n)$; see Section~\ref{sec:exact-proof}.

\subsection{Catalan moments and signed independence polynomials}\label{sec:moments}

Let $\mu$ be the probability measure on $[0,4]$ with density $\frac{1}{2\pi}\sqrt{(4-x)/x}$.

\begin{lemma}\label{lem:moments}
$C_j=\int x^j\,d\mu(x)$ for every $j\ge0$.
\end{lemma}

\begin{proof}
By the Beta integral, $\int_0^4x^{j-1/2}(4-x)^{1/2}\,dx=4^{j+1}\,\Gamma(j+\frac12)\Gamma(\frac32)/\Gamma(j+2)=2\pi C_j$.
\end{proof}

\begin{lemma}\label{lem:ears-count}
Let $B$ be a set of pairwise nonadjacent vertices with $n-|B|\ge3$. The number of triangulations in which every vertex of $B$ is an ear is $C_{N-|B|}$.
\end{lemma}

\begin{proof}
The ear diagonals of the vertices of $B$ are pairwise compatible. They cut off $|B|$ triangles and leave a polygon with $n-|B|$ vertices, which can be triangulated arbitrarily.
\end{proof}

For a graph $K$, let $I_K(t)=\sum_{A}t^{|A|}$ be its independence polynomial, where $A$ ranges over the independent sets of $K$.

\begin{lemma}\label{lem:indep}
Let $K$ be a graph whose components are paths and cycles, and let $0\le u\le1/4$. Then $0\le I_K(-u)\le(1-u)^{|V(K)|}$.
\end{lemma}

\begin{proof}
Let $\rho_j=I(-u)$ for the path with $j$ vertices. Then $\rho_0=1$, $\rho_1=1-u$ and $\rho_j=\rho_{j-1}-u\rho_{j-2}$. By induction $\rho_j\ge\frac12\rho_{j-1}>0$, since $\rho_j/\rho_{j-1}=1-u\rho_{j-2}/\rho_{j-1}\ge1-2u\ge\frac12$. For the cycle with $j\ge3$ vertices, deleting a vertex $v$ gives $I(-u)=\rho_{j-1}-u\rho_{j-3}\ge \rho_{j-1}-\frac14\rho_{j-3}\ge0$, because $\rho_{j-1}\ge\frac14\rho_{j-3}$. Since $I_K$ is multiplicative over components, $I_K(-u)\ge0$ for every graph $K$ of our class, and the class is closed under taking induced subgraphs. For any vertex $v$, $I_K(-u)=I_{K-v}(-u)-uI_{K-N[v]}(-u)$, where $N[v]$ is the closed neighbourhood of $v$. Applied to an induced subgraph $K'$ and a vertex $v'$, this identity together with nonnegativity shows that deleting a vertex never decreases the value. In particular $I_{K-N[v]}(-u)\ge I_{K-v}(-u)$, hence $I_K(-u)\le(1-u)I_{K-v}(-u)$, and the upper bound follows by induction.
\end{proof}

\subsection{Many ears: forcing target ears}\label{sec:regimeA}

Since $d$ is symmetric, we may assume that $e(T)\ge\alpha n$. Let $E$ be the set of ears of $T$ and $h=|E|$; the vertices of $E$ are pairwise nonadjacent. Call a triangulation $X$ \emph{closed} if no vertex of $E$ has degree one in $X$.

If $v\in E$ has a single diagonal $vp$ in $X$, then the ear diagonal $\{v-1,v+1\}\in T$ crosses exactly the diagonals of $X$ at $v$, that is, only $vp$. By Lemma~\ref{lem:safe}, flipping $vp$ creates the ear at $v$ and decreases the distance to $T$ by one. Such a flip never destroys the ear of another vertex $u\in E$: the removed diagonal $vp$ cannot be the ear diagonal $\{u-1,u+1\}$, because $u$ and $v$ are not adjacent. The \emph{closure} $\cl(X)$ is obtained from $X$ by repeating such flips, in a fixed order, as long as possible; let $c(X)\le h$ be the number of flips used. Then $\cl(X)$ is closed and
\begin{equation}\label{eq:closure}
d(\cl(X),T)\;=\;d(X,T)-c(X).
\end{equation}

\begin{lemma}\label{lem:dijkstra}
Let $\mathcal{G}$ be the weighted directed graph on the closed triangulations with an arc from $X$ to $\cl(Y)$ of weight $1+c(Y)$ for every flip from $X$ to $Y$. Then the weighted distance from every closed $X$ to $T$ in $\mathcal G$ equals $d(X,T)$. In particular, $d(S,T)=c(S)+\mathrm{dist}_{\mathcal G}(\cl(S),T)$.
\end{lemma}

\begin{proof}
Every path in $\mathcal G$ corresponds to a flip sequence of the same total weight, so $\mathrm{dist}_{\mathcal G}(X,T)\ge d(X,T)$. Conversely, we use induction on $d(X,T)$; note that $T$ is closed. If $X\ne T$ is closed, let $X\to Y$ be the first flip of a geodesic from $X$ to $T$. By~\eqref{eq:closure} and induction, $\mathrm{dist}_{\mathcal G}(\cl(Y),T)=d(Y,T)-c(Y)=d(X,T)-1-c(Y)$, and the arc from $X$ to $\cl(Y)$ has weight $1+c(Y)$.
\end{proof}

Let $G_E$ be the graph on $E$ in which two vertices are adjacent if their cyclic distance is two. Its components are paths, or $G_E$ is a single cycle.

\begin{lemma}\label{lem:closed}
For $n\ge7$, the number of closed triangulations is
\begin{equation}\label{eq:closedcount}
\int\sum_{M}(-1)^{|M|}\,x^{N-h-|M|}(x-1)^{h-2|M|}\,d\mu(x)\;\le\;2^h+3^N+4^N\bigl(\tfrac34\bigr)^h,
\end{equation}
where $M$ ranges over the matchings of $G_E$.
\end{lemma}

\begin{proof}
For $B\subseteq E$, let $D_B$ be the set of triangulations in which every vertex of $B$ has degree one. By inclusion--exclusion, the number of closed triangulations is $\sum_{B\subseteq E}(-1)^{|B|}|D_B|$. Flipping the diagonals of all vertices of $B$ maps $D_B$ injectively to the triangulations with ears at all vertices of $B$. These flips do not interfere: the quadrilaterals of two vertices of $B$ could only share a triangle if both vertices were joined to each other by their unique diagonals, which is impossible for $n\ge5$. A triangulation $X'$ with ears at all of $B$ is in the image if and only if the inverse flips can be performed independently, that is, if and only if no two ear diagonals of $B$ border the same triangle of $X'$. This can only happen for two vertices $v,v+2\in B$, and then the common triangle is $(v-1)(v+1)(v+3)$; we call this a \emph{pair event} for $\{v,v+2\}$. Pair events for a set of pairs can occur simultaneously only if the pairs form a matching in $G_E$, since the ear diagonal of $v$ borders only one triangle on its outer side, and three ear diagonals bordering the same triangle would force $n=6$. For a matching $M$ in $G_E[B]$, the triangulations with ears at $B$ and pair events for all pairs of $M$ are counted by clipping the ears of $B$ and then the middle vertex of each pair, which gives $C_{N-|B|-|M|}$. By inclusion--exclusion over pair events,
\[ |D_B|=\sum_{M}(-1)^{|M|}C_{N-|B|-|M|}, \]
where $M$ ranges over the matchings of $G_E[B]$. Substituting this, exchanging the sums, and using Lemma~\ref{lem:moments}, the number of closed triangulations is
\[ \int\sum_M(-1)^{|M|}x^{N-|M|}\sum_{V(M)\subseteq B\subseteq E}(-1/x)^{|B|}\,d\mu(x)=\int\sum_M(-1)^{|M|}x^{N-h-|M|}(x-1)^{h-2|M|}\,d\mu(x). \]
For the bound, write the integrand as $x^N(1-1/x)^h\sum_M(-u)^{|M|}$ with $u=1/(x(x-1)^2)$. Matchings of $G_E$ are independent sets of its line graph, whose components are again paths and cycles. For $3\le x\le4$ we have $u\le1/12$, so by Lemma~\ref{lem:indep} the integrand lies between $0$ and $4^N(3/4)^h$. For $1\le x\le3$, the absolute values of the terms increase with $x$, and at $x=3$ they add up to $3^N(2/3)^h\sum_M12^{-|M|}\le3^N(2/3)^h(13/12)^h\le3^N$, since $G_E$ has at most $\binom{h}{j}$ matchings of size $j$. For $0\le x\le1$, every term has absolute value at most $1$, and there are at most $2^h$ matchings. Since $\mu$ is a probability measure, the bound follows.
\end{proof}

\begin{proposition}\label{prop:regimeA}
If $e(T)\ge\alpha n$, Dijkstra's algorithm on $\mathcal G$ computes $d(S,T)$ and a geodesic in time and space $\Ostar\bigl(4^N(3/4)^{\alpha n}\bigr)$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:dijkstra}, Dijkstra's algorithm from $\cl(S)$ in $\mathcal G$ computes the distance; recording the closure flips along the arcs gives a geodesic. It explores only closed triangulations, each with at most $n-3$ arcs, and every arc is computed in polynomial time. By Lemma~\ref{lem:closed} and $h\ge\alpha n$, there are $\Ostar(4^N(3/4)^{\alpha n})$ closed triangulations; the terms $2^h$ and $3^N$ are smaller.
\end{proof}

\subsection{Many simple vertices: deleting or keeping spokes}\label{sec:regimeB}

For $D\subseteq J$, let $S-D$ and $T-D$ be obtained by deleting the vertices of $D$ one at a time, each together with its unique diagonal, as in Lemma~\ref{lem:deletion}.

\begin{lemma}\label{lem:spokes}
For every $D\subseteq J$, the triangulations $S-D$ and $T-D$ of $P-D$ are well defined, and every $v\in J\setminus D$ has exactly one diagonal in each of them, namely $vp_v$ and $vq_v$.
\end{lemma}

\begin{proof}
The apex $p_v$ of $v\in J$ has degree at least two in $S$, as shown for runs in Section~\ref{sec:geodesics}, so it is not in $J$; the same holds for $q_v$. Deleting a vertex $u$ with its diagonal $up$ lowers the degree of $p$ and leaves the degrees of all other remaining vertices unchanged, unless some diagonal becomes a boundary edge. We show that $vp_v$ never becomes a boundary edge. Suppose all vertices on one of the open boundary arcs between $v$ and $p_v$ had degree one in $S$. Consecutive vertices of degree one in $S$ have the same apex, as in Section~\ref{sec:geodesics}; so all vertices of the arc would have the apex $p_v$, including the last one, which is a boundary neighbour of $p_v$, a contradiction. Hence each of the two open arcs between $v$ and $p_v$ contains a vertex of degree at least two in $S$, which is not in $J$ and is never deleted. The same argument applies to $T$.
\end{proof}

Let $d_D=d(S-D,T-D)$. Let $A_D$ be the distance from $S-D$ to $T-D$ in the subgraph of $\F(P-D)$ induced by the triangulations that contain, for every $v\in J\setminus D$, at least one of the two diagonals $vp_v$ and $vq_v$; set $A_D=\infty$ if $T-D$ cannot be reached.

\begin{lemma}\label{lem:recurrence}
For every $D\subseteq J$,
\[ d_D\;=\;\min\Bigl(\{A_D\}\cup\bigl\{2+d_{D\cup\{v\}}: v\in J\setminus D\bigr\}\Bigr). \]
\end{lemma}

\begin{proof}
Clearly $d_D\le A_D$, and $d_D\le2+d_{D\cup\{v\}}$ by Lemmas~\ref{lem:deletion} and~\ref{lem:spokes}. Conversely, let $\gamma$ be a geodesic from $S-D$ to $T-D$. If every triangulation of $\gamma$ contains, for every $v\in J\setminus D$, one of $vp_v$ and $vq_v$, then $A_D\le d_D$. Otherwise, some triangulation of $\gamma$ contains neither diagonal of some $v$, and $d_D=2+d_{D\cup\{v\}}$ by the equality case of Lemma~\ref{lem:deletion}.
\end{proof}

\begin{proposition}\label{prop:regimeB}
The values $d_D$, $D\subseteq J$, together with geodesics, can be computed in time and space $\Ostar\bigl(3^gC_{N-g}\bigr)=\Ostar\bigl(4^N(3/4)^g\bigr)$.
\end{proposition}

\begin{proof}
Compute $d_D$ in order of decreasing $|D|$, using Lemma~\ref{lem:recurrence}, where $A_D$ is computed by breadth-first search. Let $a=g-|D|$. Every triangulation explored in the search for $A_D$ contains, for each $v\in J\setminus D$, one of two prescribed diagonals, which gives at most $2^a$ choices. The $a$ chosen diagonals are distinct, since their endpoints other than $v$ are not in $J$, and if they are pairwise compatible, they dissect $P-D$ into cells with $m_1+2,\dots,m_{a+1}+2$ vertices, where $\sum m_i=N-|D|$. The number of completions is $\prod_iC_{m_i}\le C_{N-|D|-a}=C_{N-g}$, because $C_iC_j\le C_{i+j-1}$ for $i,j\ge1$, which follows from the fact that the ratios $C_{m+1}/C_m$ increase. Summing $2^{g-|D|}C_{N-g}$ over all $D\subseteq J$ gives $3^gC_{N-g}$. A geodesic is recovered by recording, for each $D$, which option attains the minimum, together with the search trees.
\end{proof}

\subsection{The general case: a pruned breadth-first search}\label{sec:regimeC}

Now assume that $e(S)<\alpha n$, $e(T)<\alpha n$ and $g<\alpha n$.

\subsubsection{Good vertices}

Let $R\in\{S,T\}$. The \emph{diagonal graph} of $R$ is the graph whose vertices are the non-ears of $R$ and whose edges are the diagonals of $R$. It is connected, because two diagonals of $R$ that bound a common triangle share an endpoint and the dual tree is connected. It has $n-e(R)$ vertices and $n-3$ edges, so exactly $e(R)-2$ of its edges lie outside a fixed spanning tree. Choose one endpoint of each of these edges and \emph{discard} it. The diagonals of $R$ between vertices that are not discarded form a forest; fix a proper $2$-colouring of it, with colour classes $A^1_R$ and $A^2_R$, assigning isolated vertices arbitrarily. Thus no diagonal of $R$ joins two vertices of the same colour class.

Let $H$ be the set of vertices that are not in $J$, not ears of $S$ or $T$, not endpoints of a diagonal of cyclic length two in $S$ or $T$, and not discarded for $S$ or for $T$. A diagonal of cyclic length two is an ear diagonal, so $R$ has exactly $e(R)$ of them, and
\begin{equation}\label{eq:Hsize}
|H|\;\ge\;n-g-4\bigl(e(S)+e(T)\bigr)\;\ge\;(1-9\alpha)\,n=0.9127\,n.
\end{equation}
A vertex $v\in H$ has degree at least one in both $S$ and $T$ and is not simple, so its degree is at least two in $S$ or in $T$. We \emph{assign} $v$ to such an endpoint $R$, and we let $A(v)$ be the colour class of $R$ that contains $v$. No diagonal of cyclic length two of $R$ is incident to $v$.

\subsubsection{Auxiliary triangulations and tags}

For $R\in\{S,T\}$, a colour class $A$ of $R$ and a sign $\sigma\in\{-1,+1\}$, let $f(v)=v+\sigma$ for $v\in A$ and $f(v)=v$ otherwise. The map $f$ weakly preserves the cyclic order. Along a maximal block of consecutive vertices of $A$, the whole block shifts by one position, and exactly one pair of vertices, at the end of the block, gets the same image. So $f$ is a contraction of disjoint pairs of adjacent vertices, followed by a relabelling, and the labels that do not occur as images are pairwise nonadjacent. By Lemma~\ref{lem:contraction}, $f(R)$ is a triangulation of the polygon on the image labels, which has at least $n/2$ vertices. An elementary contraction removes the dual node of the triangle on the contracted edge, which is a leaf or a node of degree two, so it does not increase the number of ears. Now reinsert every missing label $a$ into the boundary edge $\{a-1,a+1\}$, joining it to the third vertex of the triangle on that edge. This keeps all diagonals and creates no new ears: if the triangle had one further boundary side, it is replaced by one ear triangle and one non-ear triangle, and otherwise by two non-ear triangles. The resulting triangulation $Q=Q(R,A,\sigma)$ of $P$ satisfies
\begin{equation}\label{eq:Qears}
e(Q)\;\le\;e(R).
\end{equation}
There are eight such auxiliary triangulations.

\begin{lemma}\label{lem:tags}
Let $v\in H$ be assigned to $R$, let $vp\in R$, let $\sigma\in\{-1,+1\}$, and suppose that $F=(v+\sigma)p$ is neither in $R$ nor a boundary edge. Then:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item every diagonal of $R$ that crosses $F$ is incident to $v$;
\item $F$ has cyclic length at least three, and $F\in Q(R,A(v),\sigma)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) One open boundary arc of $F$ contains $v$, and the other is contained in an open arc of $vp$. A diagonal crossing $F$ with an endpoint in the first arc other than $v$ would cross $vp$.

(b) The diagonal $vp$ has cyclic length at least three, since no diagonal of length two of $R$ is incident to $v$. If $F$ had length two, then $vp$ would cut off a quadrilateral $v,v+\sigma,v+2\sigma,p$, which $R$ triangulates by $F$ or by $v(v+2\sigma)$; the first is excluded by assumption and the second because $v(v+2\sigma)$ has length two. Hence both open arcs of $F$ contain two consecutive labels, at least one of which is an image label. The endpoint $p$ is not in $A(v)$: either $p$ is discarded, or $vp$ joins two vertices that are not discarded and is therefore an edge of the forest, whose colouring is proper. Hence $f(v)=v+\sigma$ and $f(p)=p$, and by Lemma~\ref{lem:contraction}(a), $F=f(v)f(p)$ is a diagonal of $f(R)$, which the reinsertion keeps.
\end{proof}

In the situation of Lemma~\ref{lem:tags} we say that $F$ is \emph{tagged with $v$} in $Q(R,A(v),\sigma)$. Each chord is tagged with at most one vertex in a given $Q$: if $F$ were tagged with $v$ and $w$, then, since $F\notin R$, some diagonal of $R$ crosses $F$, and by Lemma~\ref{lem:tags}(a) it is incident to both $v$ and $w$. So it would be the diagonal $vw\in R$, joining two vertices of the colour class $A(v)=A(w)$, which is impossible.

\subsubsection{A charging lemma}

For a triangulation $U$, let $E_H(U)$ be the number of ears of $U$ in $H$, and for each auxiliary triangulation $Q$ let $B_Q(U)$ be the number of ears $v$ of $U$ such that some chord tagged with $v$ in $Q$ belongs to $U$. For $R\in\{S,T\}$, let
\[ x_R(U)\;=\;d(R,U)-\bigl(n-3-c_R(U)\bigr). \]
By Corollary~\ref{cor:convex}(c), $x_R(U)$ is the number of temporary diagonals, absent from both $R$ and $U$, on any geodesic from $R$ to $U$.

\begin{lemma}[Charging]\label{lem:charging}
For every triangulation $U$,
\begin{equation}\label{eq:charging}
E_H(U)\;\le\;2\bigl(x_S(U)+x_T(U)\bigr)+\sum_QB_Q(U),
\end{equation}
where the sum is over the eight auxiliary triangulations.
\end{lemma}

\begin{proof}
For $R\in\{S,T\}$ fix a geodesic $\gamma_R$ from $R$ to $U$. Let $v\in H$ be an ear of $U$ assigned to $R$. Its ear diagonal is absent from $R$, because $\deg_R(v)\ge2$, so it is inserted on $\gamma_R$, by a flip in the quadrilateral $(v-1)v(v+1)p$ that removes $vp$ for some $p$. We charge $v$ as follows.
\begin{itemize}[leftmargin=1.5em]
\item If $vp\notin R$, then $vp$ is a temporary diagonal of $\gamma_R$, since it is absent from $U$; charge $v$ to $vp$.
\item If $vp\in R$, then $(v-1)p$ and $(v+1)p$ are not both in $R\cup\partial P$, for otherwise $vp$ would be the only diagonal of $R$ at $v$. Choose $\sigma$ with $F=(v+\sigma)p\notin R\cup\partial P$; it is present at the flip. If $F\notin U$, then $F$ is a temporary diagonal of $\gamma_R$; charge $v$ to $F$. If $F\in U$, then $F$ is tagged with $v$ in $Q(R,A(v),\sigma)$, and $v$ is counted by $B_Q(U)$; charge $v$ to $Q$.
\end{itemize}
The ears charged to auxiliary triangulations contribute at most $\sum_QB_Q(U)$. It remains to show that each temporary diagonal $F=ab$ of $\gamma_R$ receives at most two charges from vertices assigned to $R$. A charge of the first kind to $F$ comes from $a$ or $b$. A charge of the second kind comes from a boundary neighbour $v$ of $a$ or $b$ with $F=(v+\sigma)p$, and by Lemma~\ref{lem:tags}(a) every diagonal of $R$ crossing $F$ is incident to $v$. Since $F\notin R$, some diagonal of $R$ crosses $F$; so at most two vertices give charges of the second kind, and if two do, the diagonal joining them belongs to $R$. If $a$ gives a charge of the first kind, then $a$ is an ear of $U$, so its boundary neighbours are not; charges of the second kind can then only come from $b-1$ and $b+1$. If both did, the diagonal $(b-1)(b+1)$ of length two would belong to $R$, and $b\pm1\notin H$, a contradiction. If both $a$ and $b$ give charges of the first kind, no charge of the second kind is possible. In all cases $F$ receives at most two charges. Summing over the temporary diagonals of $\gamma_S$ and $\gamma_T$ proves~\eqref{eq:charging}.
\end{proof}

\subsubsection{The tests}

If $U$ lies on a geodesic from $S$ to $T$, then by~\eqref{eq:fan},
\[ d(S,U)+d(U,T)\;=\;2(n-3)-c_S(U)-c_T(U)+x_S(U)+x_T(U)\;=\;d(S,T)\;\le\;2(n-3), \]
so $x_S(U)+x_T(U)\le c_S(U)+c_T(U)$, and~\eqref{eq:charging} gives
\begin{equation}\label{eq:geodesic-test}
E_H(U)\;\le\;2\bigl(c_S(U)+c_T(U)\bigr)+\sum_QB_Q(U)\;\le\;4\max\bigl(c_S(U),c_T(U)\bigr)+8\max_QB_Q(U).
\end{equation}
We say that $U$ \emph{passes} if
\begin{equation}\label{eq:tests}
E_H(U)<0.1973\,n,\quad\text{or}\quad\max\bigl(c_S(U),c_T(U)\bigr)\ge0.023\,n,\quad\text{or}\quad\max_QB_Q(U)\ge0.0131\,n.
\end{equation}
Since $4\cdot0.023+8\cdot0.0131=0.1968<0.1973$, inequality~\eqref{eq:geodesic-test} shows that every triangulation on every geodesic from $S$ to $T$ passes. Breadth-first search from $S$ in the subgraph of $\F(P)$ induced by the triangulations that pass therefore computes $d(S,T)$ and a geodesic. Each test takes polynomial time.

\subsubsection{Counting the triangulations that pass}

\begin{lemma}[Shared diagonals]\label{lem:overlap}
For every triangulation $R$ and every $0<y<1$,
\begin{equation}\label{eq:overlap}
\sum_U(1+y)^{c_R(U)}\;\le\;4^N(1-y)^{-(e(R)-1)},
\end{equation}
where $U$ ranges over all triangulations of $P$.
\end{lemma}

\begin{proof}
Expanding $(1+y)^{c_R(U)}=\sum_{D\subseteq R\cap U}y^{|D|}$, the left-hand side equals $\sum_{D\subseteq R}y^{|D|}\,t(D)$, where $t(D)$ is the number of triangulations containing $D$. Identify the diagonals of $R$ with the edges of its dual tree $\tau$, which has $N$ nodes. Removing the edges $D$ from $\tau$ leaves components with $m_1,m_2,\dots$ nodes, $\sum m_i=N$; they correspond to the cells of the dissection by $D$, which have $m_i+2$ vertices. Hence $t(D)=\prod_iC_{m_i}=4^N\prod_ib_{m_i}$ with $b_m=C_m/4^m$. The sequence $(b_m)_{m\ge1}$ is decreasing, since $b_{m+1}/b_m=(2m+1)/(2m+4)$, and $\sum_{m\ge1}b_m=1$, by evaluating the generating function $\sum_mC_mt^m=(1-\sqrt{1-4t})/(2t)$ at $t=1/4$.

Root $\tau$ at a leaf and decompose it into vertex-disjoint downward paths: one path starts at the root, and at every node one path continues into one of the children while a new path starts at each other child. Every path ends at a leaf other than the root, and different paths end at different leaves, so there are $e(R)-1$ paths.

Fix $D$. Each component $K$ of $\tau-D$ has a topmost node, which lies on some path $\pi$. The segment of $\pi$ from this node to the next edge of $D$ on $\pi$, or to the end of $\pi$, lies in $K$; we call it the topmost segment of $K$. Since $b$ is decreasing, $b_{|K|}\le b_\ell$, where $\ell$ is the number of nodes of the topmost segment. If a path $\pi$ with $m$ nodes contains $j$ edges of $D$, it is cut into segments with $\ell_0,\dots,\ell_j$ nodes, from top to bottom. The segments after the first are topmost segments. The first segment is topmost if $\pi$ starts at the root or if the edge from the top of $\pi$ to its parent is in $D$; otherwise it belongs to the component of the parent and is not a topmost segment. The choices of $D$ on the different paths, including the edges above them, are independent. Hence the left-hand side of~\eqref{eq:overlap} is at most $4^N\prod_\pi\Phi(|\pi|)$, where
\[ \Phi(m)\;=\;\sum_{j\ge0}\;\sum_{\substack{\ell_0+\dots+\ell_j=m\\ \ell_i\ge1}}y^j\bigl(1+y\,b_{\ell_0}\bigr)\prod_{i=1}^jb_{\ell_i}; \]
the term $yb_{\ell_0}$ accounts for the edge above $\pi$ being in $D$, and for the root path we use $b_{\ell_0}\le1+yb_{\ell_0}$. Let $L_j$ be the sum of $j$ independent random variables with distribution $(b_\ell)_{\ell\ge1}$, with $L_0=0$. Then
\[ \Phi(m)\;=\;\sum_{j\ge0}y^j\,\Pr(L_j\le m-1)+\sum_{j\ge1}y^j\,\Pr(L_j=m)\;\le\;\sum_{j\ge0}y^j\;=\;\frac{1}{1-y}.\qedhere \]
\end{proof}

\begin{lemma}[Tagged ears]\label{lem:tagged}
For every auxiliary triangulation $Q$, every $j\ge0$ and every $0<y<2$,
\begin{equation}\label{eq:tagged}
\sum_U\binom{B_Q(U)}{j}\;\le\;2^{-j}\sum_U\binom{c_Q(U)}{j}\qquad\text{and}\qquad\sum_U(1+y)^{B_Q(U)}\;\le\;4^N\bigl(1-\tfrac y2\bigr)^{-(e(Q)-1)}.
\end{equation}
\end{lemma}

\begin{proof}
The left-hand side of the first inequality counts pairs $(U,Z)$, where $Z$ is a set of $j$ vertices counted by $B_Q(U)$. For each $v\in Z$ choose the first chord tagged with $v$ that belongs to $U$, in a fixed order. This gives a set $\mathcal{F}\subseteq Q\cap U$ of $j$ distinct chords, since each chord has at most one tag, and $\mathcal F$ determines $Z$ as the set of tags. Hence the left-hand side is at most the sum, over all sets $\mathcal F$ of $j$ tagged chords of $Q$, of the number of triangulations $U\supseteq\mathcal F$ in which every tag of $\mathcal F$ is an ear. The right-hand side is $2^{-j}$ times the sum, over all $j$-subsets $\mathcal F$ of $Q$, of the number of $U\supseteq\mathcal F$. So it suffices to show that for a uniformly random $U\supseteq\mathcal F$, all tags are ears with probability at most $2^{-j}$.

Given $\mathcal F\subseteq U$, the cells of the dissection by $\mathcal F$ are triangulated independently and uniformly. A tag that is an endpoint of a chord of $\mathcal F$ cannot be an ear. Every other tag $v$ lies in a single cell, both boundary edges at $v$ are sides of that cell, and $v$ must be an ear of the triangulation of the cell. A triangular cell contains no tag, because the third side of a triangle $(v-1)v(v+1)$ would be a chord of $\mathcal F$ of length two, while tagged chords have length at least three. Consider a cell with $m+2$ vertices containing $r\ge1$ tags, which we may assume to be pairwise nonadjacent. If $m+2\ge5$, clipping the $r$ ears leaves a polygon with at least three vertices. If the cell is a quadrilateral, it cannot contain two opposite tags, since all four of its sides would then be boundary edges of $P$. So in all cases $m-r\ge1$, and the probability that all $r$ tags are ears is $C_{m-r}/C_m\le2^{-r}$, because $C_i/C_{i+1}=(i+2)/(4i+2)\le\frac12$ for $i\ge1$. Multiplying over the cells proves the first inequality. For the second, expand $(1+y)^{B_Q(U)}=\sum_jy^j\binom{B_Q(U)}{j}$, apply the first inequality, and then Lemma~\ref{lem:overlap} with $y/2$ and $R=Q$.
\end{proof}

\begin{lemma}[Few ears]\label{lem:fewears}
For every $0<z<1$,
\begin{equation}\label{eq:fewears}
\sum_Uz^{E_H(U)}\;\le\;(3-z)^n+4^N\Bigl(1-\frac{1-z}{4}\Bigr)^{|H|}.
\end{equation}
\end{lemma}

\begin{proof}
Write $z^{E_H(U)}=\sum_B(z-1)^{|B|}$, where $B$ ranges over the sets of ears of $U$ in $H$. Ears are pairwise nonadjacent, and by Lemmas~\ref{lem:ears-count} and~\ref{lem:moments},
\[ \sum_Uz^{E_H(U)}\;=\;\sum_B(z-1)^{|B|}\,C_{N-|B|}\;=\;\int x^N\,I_K\bigl(-(1-z)/x\bigr)\,d\mu(x), \]
where $B$ now ranges over the subsets of $H$ that are independent in the subgraph $K$ of the boundary cycle induced by $H$. For $2\le x\le4$, Lemma~\ref{lem:indep} with $u=(1-z)/x\le1/4$ bounds the integrand by $x^N(1-(1-z)/x)^{|H|}$, which increases with $x$ and is at most $4^N(1-(1-z)/4)^{|H|}$. For $0\le x\le2$, the absolute value of the integrand is at most $\sum_{B\subseteq H}(1-z)^{|B|}2^{N-|B|}\le2^n\bigl(1+(1-z)/2\bigr)^n=(3-z)^n$.
\end{proof}

\begin{proposition}\label{prop:regimeC}
If $e(S),e(T),g<\alpha n$, the pruned breadth-first search computes $d(S,T)$ and a geodesic in time and space $\Ostar(3.98892^n)$.
\end{proposition}

\begin{proof}
It suffices to bound the number of triangulations that pass each test in~\eqref{eq:tests}. By Lemma~\ref{lem:fewears} with $z=0.83$ and~\eqref{eq:Hsize}, the number of triangulations with $E_H(U)<0.1973n$ is at most $z^{-0.1973n}\sum_Uz^{E_H(U)}$, which is $\Ostar$ of
\[ \bigl(4\cdot0.83^{-0.1973}\cdot0.9575^{0.9127}\bigr)^n+\bigl(2.17\cdot0.83^{-0.1973}\bigr)^n. \]
By Lemma~\ref{lem:overlap} with $y=0.4$ and $e(R)<\alpha n$, the number with $c_R(U)\ge0.023n$ is at most $1.4^{-0.023n}\cdot4^N\cdot0.6^{-\alpha n}$. By Lemma~\ref{lem:tagged} with $y=0.72$ and~\eqref{eq:Qears}, the number with $B_Q(U)\ge0.0131n$ is at most $1.72^{-0.0131n}\cdot4^N\cdot0.64^{-\alpha n}$. The numerical values are given in Table~\ref{tab:bases}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:exact}}\label{sec:exact-proof}

\begin{table}[t]
\centering
\begin{tabular}{@{}lll@{}}
\toprule
Search or test & Base before polynomial factors & Value \\
\midrule
Regimes (A) and (B) & $4\,(3/4)^{\alpha}$ & $3.9888535$ \\
Few ears in $H$ & $4\cdot0.83^{-0.1973}\cdot0.9575^{0.9127}$ & $3.9885152$ \\
\quad (second term) & $2.17\cdot0.83^{-0.1973}$ & $2.2512599$ \\
Many shared diagonals & $4\cdot1.4^{-0.023}\cdot0.6^{-\alpha}$ & $3.9888801$ \\
Many tagged ears & $4\cdot1.72^{-0.0131}\cdot0.64^{-\alpha}$ & $3.9889135$ \\
\bottomrule
\end{tabular}
\caption{Exponential bases of the searches, for $\alpha=0.0097$; here $1-9\alpha=0.9127$ and $1-(1-0.83)/4=0.9575$.}
\label{tab:bases}
\end{table}

The algorithm of Section~\ref{sec:exact-overview} is correct by Propositions~\ref{prop:regimeA}, \ref{prop:regimeB} and~\ref{prop:regimeC}. The union of tests in regime~(C) consists of one test for few ears, two for shared diagonals and eight for tagged ears; every triangulation has $n-3$ neighbours, and every test takes polynomial time. By Table~\ref{tab:bases}, the largest base is $3.9889135<3.989$, so the strictly larger base $3.989$ absorbs all polynomial factors. Storing predecessors in the searches, together with the closure flips and the choices in the recurrence, recovers a shortest flip sequence within the same time and space bounds. \qed

\section{Concluding remarks}\label{sec:concl}

Both results only just break the barriers, showing that they are not inherent to the problem. The most immediate questions are quantitative. On the approximation side, Remark~\ref{rem:constants} shows that the selection of a single type of runs and the double fan route in the contracted polygon cost most of the gain; switching runs of several types in one tour and joining the tour to the inputs more cheaply would improve the ratio considerably, and the structure lemma alone does not rule out ratios around $1.92$. On the hardness side, it would be very interesting to know whether convex flip distance is APX-hard. For exact algorithms, the obvious questions are whether the base can be improved substantially, for instance by combining the tests with the decomposition of Section~\ref{sec:decomp}, and whether some base below $4$ can be achieved in polynomial space.

\end{document}